\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype,enumitem,booktabs}
\usepackage[dvipsnames]{xcolor}
\definecolor{ink}{RGB}{18,68,91}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={The common two-block theory of three nonuniform degree orders},
 pdfauthor={David Ganz},pdfsubject={Complexity theory and computability}]{hyperref}
\setlist{itemsep=2pt,topsep=5pt,leftmargin=1.8em}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}

\newcommand{\PP}{\mathsf P/\mathrm{poly}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\D}{\mathcal D}
\newcommand{\dm}{\operatorname{DM}}
\newcommand{\dolink}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\axlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{\vspace{-2.2em}\bfseries The common two-block theory of three\\ nonuniform degree orders}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We order arbitrary binary languages by nonuniform reductions using polynomial-size oracle circuits, bounded-round oracle $\mathrm{NC}^1$ or oracle $\mathrm{TC}^0$. The three degree orders satisfy exactly the same universal-existential sentences in order, equality and bottom. Their common theory in this fragment is $\Pi_2^{\rm P}$-complete, even allowing joins of universal variables. It coincides with the corresponding theory of polynomial-time Turing degrees of recursive sets. A finite test uses only a preorder on the subterms of the universal tuple and pairs of names witnessing its cuts.

For each fixed base language $B$, almost every fair-coin language $R$ gives the following simultaneous representation. If $S\subseteq T$ are sets of lengths with infinite difference, the interval from $B\oplus R_S$ to $B\oplus R_T$ contains every nontrivial bounded lattice of size at most $\aleph_1$, with both endpoints prescribed. Here $R_S$ keeps the words of $R$ of lengths in $S$. The same representatives work in all three orders, and meets hold against arbitrary common lower degrees. Each countable bounded lattice with distinct endpoints has a copy extending to all bounded posets of size at most $\aleph_1$ containing it as a bounded sublattice. The extensions preserve existing finite operations and missing nonempty finite meets. The existential theory with joins, partial meet graphs and meet-existence predicates is $\mathrm{NP}$-complete, with both endpoints named in the intervals and bottom named in the full orders. For unrestricted polynomial size every countable finitely satisfiable system of quantifier-free order formulas with parameters has a simultaneous solution.
\end{abstract}

\section{Introduction}

Two incomparable degrees can have a nonzero common lower bound, or
they may have only zero in common. Which finite lists of alternatives
for common lower bounds, or for several related degrees, work for
\emph{every} assignment of the parameters?

For arbitrary languages and a separate circuit at each input length,
write $\D_{\rm size}$, $\D_{\rm log}$ and $\D_{\rm thr}$ for
the resulting orders with unrestricted polynomial size, logarithmic
binary depth and bounded oracle nesting, and constant threshold depth,
respectively. Section~\ref{sec:models} specifies the gates and costs.
In each case $0$ denotes the least degree and $\oplus$ is tagged union,
which represents join. We often write a representative for its degree.

\begin{main}[Decision]\label{th:A}
The three orders agree on all sentences
 $\forall\bar a\ \exists\bar x\ \varphi(\bar a,\bar x)$
with quantifier-free matrix in the language of order, equality and bottom. They agree also with the
polynomial-time Turing degrees of recursive sets. The same theory holds in every nonuniform upper cone with its own bottom and in the polynomial-time Turing degrees above any $D$ restricted to $D$-computable sets. Truth is
$\Pi_2^{\rm P}$-complete under polynomial-time many-one reductions.
These assertions persist if terms in the universal variables may use
finite joins. For the reverse prefix in the pure order language with
bottom, truth is $\Sigma_2^{\rm P}$-complete.
\end{main}

Shore and Slaman \cite[Theorems 3.7, 3.9 and 3.11]{SS} proved
recursive lattice embeddability, extendibility and decidability of the
two-quantifier order theory for polynomial-time Turing degrees of
recursive sets. Their proof uses the lattice method from the analysis
of the Turing degrees \cite{Shore,Lerman}. The distinction between recursive
sets and arbitrary sets is material even in their discussion of
extension problems \cite[\S 4]{SS}. Earlier, Ambos-Spies
\cite{AS} embedded countable distributive lattices in intervals of
polynomial-time degrees. Merkle \cite{Merkle} developed such results
for abstract bounded reducibilities on recursive sets. The
quantifier bound matters. Shinoda and Slaman \cite{ShS} interpreted
first-order arithmetic in the unrestricted first-order theory of
the uniform polynomial-time Turing degrees of recursive sets.
We ask only about the indicated fragments.

Here both the domain and the reductions change. A length-dependent
choice of circuits allows arbitrary sets of lengths to carry data.
A diagonal argument can exclude all circuits of a prescribed budget
at once. On the other hand, an independent choice at every length
also gives a prospective common lower bound great freedom. To realize a
lattice we must show that \emph{every} such lower bound reduces to the
designated meet. We do this by estimating agreement of whole truth
tables and converting sufficiently probable tables into exact
circuits. The agreement of these order theories leaves the equality and
separation questions for the underlying circuit classes untouched.

For $S\subseteq\N=\{0,1,\ldots\}$ let $R_S=\{w\in R:|w|\in S\}$.
Give the space of binary languages independent fair bits, one for each
word. The next theorem includes the finite representations needed for
Theorem~\ref{th:A}.

\begin{main}[Intervals of one random language]\label{th:B}
Fix a binary language $B$. For almost every $R$, simultaneously for
all $S\subseteq T\subseteq\N$ with $T\setminus S$ infinite, the intervals
\[
                 [B\oplus R_S,\ B\oplus R_T]
\]
in the three orders are nontrivial. Each admits every nontrivial
bounded lattice of cardinality at most $\aleph_1$ as a sublattice with
the given endpoints. The same languages realize each embedding in all
three orders, preserving binary meets and joins in the full orders.

All these intervals have one common $\Pi_2^{\rm P}$-complete
universal-existential theory with both endpoints named, again allowing
joins of universal variables. These conclusions hold for every
$R$ Schnorr random relative to $B$.
\end{main}

The exceptional null set may depend on $B$. The sets of lengths, the
lattice and any proposed competing lower bound can all be chosen
\emph{after} seeing the random language. For example, in the diamond
two independent tables and their bitwise exclusive-or supply the three
middle degrees. Any two suffice for the top. Proving that any common
computation factors through the bottom is the substantive reverse
implication.

\begin{main}[Extension over a fixed lattice]\label{th:fixedintro}
On a probability-one event in the setting of Theorem~\ref{th:B},
each at most countable bounded lattice with distinct endpoints
has a copy that extends to every bounded poset of size at most
$\aleph_1$ containing it as a bounded sublattice. The extensions
use the same representatives in the three orders. They preserve
both endpoints, every existing nonempty finite join and meet,
and absence of every nonempty finite meet. For a missing meet,
the common lower degrees have no countable cofinal subset.
\end{main}

Taking just the two endpoints as the parameter lattice gives a
representation of arbitrary bounded posets. For a larger parameter
lattice, the additional assertion is that its representatives
can be chosen before any extensions are requested. This distinction
has consequences for systems of constraints over fixed constants
(Corollary~\ref{cor:fixed}).

\begin{main}[Countable diagrams and gaps]\label{th:C}
In $\D_{\rm size}$ every countable finitely satisfiable system of
quantifier-free order formulas in countably many unknowns with fixed
parameters has a solution. The same holds in each closed interval. In every
strict interval the least cardinality of a finitely satisfiable,
unsatisfiable system is $\aleph_1$, already for comparisons with a
single unknown.
\end{main}

For the decision procedure we first solve signed systems with
parameters (Section~\ref{sec:cuts}). Section~\ref{sec:decision} reduces
the universal quantifier to finite orders on the names appearing in
the sentence. It uses just one extremal realization of each such order.
Sections~\ref{sec:entropy}--\ref{sec:random} supply those realizations
and prove the stronger random interval theorem. Section~\ref{sec:noise}
classifies the existence of meets when some letters have very small
probability. Section~\ref{sec:marks} uses two such masses to prescribe
meet existence under join equations and obtain an $\mathrm{NP}$-complete
existential theory. Sections~\ref{sec:partial} and~\ref{sec:fixed}
retain the entire top oracle, prove Theorem~\ref{th:fixedintro}
and give a polynomial certificate for existential truth with
partial meet graphs and named endpoints. Section~\ref{sec:count}
establishes Theorem~\ref{th:C} for arbitrary parameters.

\section{Oracle circuits and degrees}\label{sec:models}

A circuit at input length $m$ is a finite acyclic network with
constants, negations and Boolean gates. An oracle gate of arity $q$
tests membership of the word on its $q$ ordered input wires, including
the case $q=0$. Count input nodes, gates and wires toward size, and
charge every gate one unit of depth. Fix an integer $k\ge1$ for the
family. The size bound is $(m+2)^k$ in each of the following models.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Order & Ordinary gates besides NOT & Depth bound & Oracle gates per path\\
\midrule
$\D_{\rm size}$ & binary AND, OR & none & unrestricted\\
$\D_{\rm log}$ & binary AND, OR & $k\lceil\log_2(m+2)\rceil$ & at most $k$\\
$\D_{\rm thr}$ & unbounded AND, OR, majority & $k$ & at most $k$\\
\bottomrule
\end{tabular}
\end{center}
The bounded nesting in the logarithmic model corresponds to the
$k=1$ case of the oracle depth convention of Aehlig, Cook and
Nguyen \cite[Definition 2]{ACN}, with nonuniform families here.
Majority accepts at least half. Padding with constants implements
any threshold on a list of bits.

Write $A\le C$ if some fixed budget $k$ allows computation of the
entire length-$m$ table of $A$ with oracle $C$, for every $m$.
On substitution, each query has length at most $(m+2)^k$. Replacing
it by a circuit of budget $v$ on those inputs costs polynomial size.
Along a path the logarithmic model incurs at most $k$ replacements of
depth $O_{k,v}(\log(m+2))$ each and at most $kv$ new oracle gates.
The constant-depth model has at most $k$ replacements of depth at
most $v$ each. Thus each reduction is transitive. A single query gives
reflexivity. Mutual reduction defines the degrees.

The bottom degree consists of the languages computable without an
oracle, in particular $\PP$ for $\D_{\rm size}$. Finite changes of
tables at finitely many lengths are harmless, since the fixed budget
can be increased to hardwire any finite exceptions. The join $A\oplus C$
uses the first bit to choose which language to test on the suffix,
rejecting the empty word. The two projections use one query each, and
a circuit with both branches available can select the answer by the
tag. We use fixed tags also for finite lists. The empty join is $0$.

No order has a largest degree. For a fixed oracle and budget $k$ the
circuits on $m$ bits have descriptions of length polynomial in $m$
by listing their gates and wires. For sufficiently large $m$ there
are fewer descriptions than the $2^{2^m}$ possible tables. Defeat
successive budgets on distinct lengths and join the resulting language
to the oracle. The same conclusion for polynomial-time Turing degrees
of recursive sets follows by diagonalizing against successive clocked
machines with the given recursive oracle, using one input per machine.

\section{A cut criterion for fixed parameters}\label{sec:cuts}

A \emph{name} stands for a fixed parameter or for an unknown. Include a
name for the bottom. We allow the requirements
\begin{equation}\label{eq:signs}
                 u\le v,\qquad x\not\le\bigvee_{y\in Y}y
\end{equation}
with $Y$ a nonempty finite set of names. Regard the first kind as
directed edges. Add every true comparison of parameters and an edge
from bottom to every name. Write $\leadsto$ for reflexive transitive
reachability. Put
\[
 U(x)=\{a\text{ a parameter}: x\leadsto a\},\qquad
 L(Y)=\{a\text{ a parameter}: a\leadsto y\text{ for some }y\in Y\}.
\]
A cut $(U,L)$ \emph{passes} if there is a degree $f$ such that
\begin{equation}\label{eq:cut}
       f\le a\quad(a\in U),\qquad f\not\le\bigvee L .
\end{equation}
We use only finite $U,L$. A cut with empty $U$ passes in each full
order by the preceding paragraph.

\begin{theorem}[Signed systems]\label{th:cuts}
In all three orders a finite system \eqref{eq:signs} is solvable
exactly under the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every comparison between parameters forced by reachability is true.
\item For each negative requirement, $x$ reaches no member of $Y$.
Every cut $(U,L)$ with finite $U\subseteq U(x)$ and $L\subseteq L(Y)$
passes.
\end{enumerate}
For finite systems it suffices to test $(U(x),L(Y))$ in the second
condition. For $\D_{\rm size}$ the criterion holds also for
countable systems.
\end{theorem}

\begin{proof}
In a solution the value of $x$ is a witness for every indicated cut.
Passing the largest cut implies passing every smaller one. We give one
construction for the two sufficiency statements.

\paragraph{Data at disjoint lengths.}
Fix representatives for all parameters and enumerate them from~$1$,
stopping in the finite case. For unknowns we allocate sets of physical
lengths, called columns. Column $(i,e)$, where $i\ge1$ and $e\in\{0,1\}$,
uses physical length
\[
             M_{i,e}(n)=2^{2i+e}\bigl(2(n+2)^{p_{i,e}}+1\bigr)
\]
for a payload of length $n$. Its exponent $p_{i,e}\ge1$ is fixed when
that column is introduced. The powers of two dividing the lengths
separate columns. Within each one lengths strictly increase. An active
slice contains the value of a specified source language on the first
$n$ input bits. All other inputs give zero. At a given length a
nonuniform circuit can hardwire which case applies.

At stage $s$ start column $(s,0)$, if parameter $a_s$ exists. Its
source is the representative of $a_s$, and every unknown reachable
from $a_s$ gets the same column. Activate the entire tail after a
finite cutoff. We keep a bound $T$, initially zero, through which no
new data may be placed. Choose the cutoff to respect it.

Schedule each negative requirement infinitely often, at most one per
stage. For a scheduled $(x,Y)$ take the parameters of $U(x),L(Y)$
among the first $s$ names in the parameter enumeration. Include also
$x$ in $U$ if it is a parameter and every parameter member of $Y$ in
$L$. In a finite system use both full sets. Set $J=\bigvee L$.
Choose a representative $F$ witnessing \eqref{eq:cut}. If $x$ is a
parameter, take $F=x$, since the witness lies below $x$ and (i)
ensures the upper comparisons. In the finite case fix one choice of
$F$ for each negative requirement once and for all.

If $x$ is unknown, we will activate just one slice in column $(s,1)$
with source $F$ in each unknown reachable from $x$. No member of $Y$
receives that slice. If $x$ is a parameter there is no new slice.
In the finite construction all exponents equal one. For a countable
system take each new exponent at least as large as all the budgets
reducing its source to the first $s$ parameters reachable from its
originating name ($a_s$ or $x$). Conditions (i) and (ii) supply those
reductions.

\paragraph{Protecting a failure.}
Before adding the single slice, let $V$ be the tagged join of the
provisional representatives of $Y$, with all tails already started
left intact. Each unknown in $Y$ has only finitely many tails, from
parameters in $L$, and finitely many isolated slices. The latter can
be hardwired. Thus $V\le J$ and $F\not\le V$.

For a parameter $x$ choose an arbitrarily large $n$ where budget $s$
through $V$ fails to compute its table, and increase $T$ to at least
$(n+2)^s$. For an unknown $x$, abbreviate $M=M_{s,1}(n)$. Choose
$n$ with $M>T$ where no circuit through $V$ on $M$ inputs within the
budget-$s$ bounds at length $M$ computes $F$ on the first $n$ bits.
Such failures occur arbitrarily late. Otherwise fixing the padding
bits would give circuits for $F$ with a fixed budget on $n$ bits,
since $M$ is polynomial in $n$ for this stage, including the required
logarithmic depth comparison. Finite exceptions would be harmless.
Install the slice and increase $T$ to at least $(M+2)^s$.

The new slice does not change $V$. Later changes are beyond every
query length the defeated circuits could use, since removing tags
only shortens queries. Repetition at unbounded budgets forces each
negative requirement.

\paragraph{Verifying positive comparisons.}
For an unknown below another unknown retain precisely the active
lengths of the former, using the identical slice in the latter.
A parameter below an unknown is read from its tail with polynomial
padding and finitely many exceptions. For an unknown below $a_j$, each
active source of index $s\ge j$ has, in the countable construction,
a reduction to $a_j$ of size at most the physical length by the
exponent choice. Unused input nodes cost at most that length again.
The earlier isolated slices are finite. Earlier permanent columns use
finitely many fixed reductions by (i). In the finite construction the
entire list of sources and required target parameters is finite, so
the largest of the fixed budgets, increased for input and selection
costs, works in each model. These choices depend only on length.
This verifies the positive comparisons.
\end{proof}

\subsection{Comparison with the uniform recursive case}

Fix an arbitrary language $D$. Write $\mathcal R(D)$ for the
polynomial-time Turing degrees of sets $A$ with
\[
                  D\le_T^{\rm p} A\le_T D .
\]
On the right ordinary Turing computability is intended. A
polynomial-time reduction here is a single deterministic oracle
machine with a polynomial clock valid on every input and oracle. A
query must be written out. We can impose this clock without changing
the reducibility, by stopping a machine after a bound known to
suffice on the particular oracle. Tagged union gives joins and
the degree of $D$ is bottom. The case $D=\varnothing$ is the
classical order of polynomial-time Turing degrees of recursive sets.
There is no largest element. For $A$ in the domain use $D$ to
simulate consecutive clocked reductions to $A$ on distinct unary
inputs, complement each answer there, and join the resulting
$D$-computable language with $A$.

There are two uniform ingredients. We give the details of both to
make clear how decidability of the oracles relative to $D$ enters
the argument. The first is the delayed diagonalization method of Ladner \cite{Ladner}, in
its use for extensions by Shore and Slaman \cite[Theorem 3.9]{SS}. The second is the
look-ahead search for meets \cite[Lemmas 3.4--3.6 and Theorem 3.7]{SS},
which we present for finite lattices in
Section~\ref{sec:uniformlattice}.

\begin{proposition}\label{prop:uniform}
The finite criterion of Theorem~\ref{th:cuts} holds in
$\mathcal R(D)$, with cut witnesses in that order.
\end{proposition}

\begin{proof}
Necessity is unchanged. Under (i) and (ii) fix a $D$-computable
source for each negative requirement as in the finite construction.
Use one permanent source for each parameter, taking $D$ itself
for bottom. Assign distinct tags of a single fixed length to the
sources, distinguishing different occurrences if necessary. An
unknown carries precisely the tags whose originating names reach it.
On any carried tag it returns the corresponding source on the suffix
when the tag is active at that suffix length, and zero otherwise.
Parameter tags are always active.

We will make the schedule of the other tags polynomial-time
computable with oracle $D$ on a unary length. Each unknown computes
$D$ by a permanent tag and is $D$-computable. A comparison of
unknowns is implemented by filtering the tags. A parameter uses its
permanent tag to reduce to a reachable unknown. Each unknown below
a parameter can obtain $D$ from that parameter in polynomial time,
compute the schedule, and use the fixed reductions of its finitely
many sources to the parameter. These comparisons therefore have
uniform polynomial-time algorithms.

Enumerate all pairs of a negative requirement and a clocked
polynomial-time oracle machine. For the current pair, with
requirement $(x,Y)$, provisionally continue the schedule forever
with just the tag for this requirement active among nonpermanent
tags if $x$ is unknown, and none active otherwise. The provisional
$x$ computes its source $F$ via that tag up to finitely many
exceptions if unknown, or is $F$ if a parameter. The provisional
join of $Y$ reduces to $J=\bigvee L(Y)$, since its previous
nonpermanent data are finite. The current machine must fail on
some input for this provisional reduction. Using $D$, exhaustive
search finds such an input. Continue the current schedule through
its length and the lengths of all queries in that computation.
Subsequent phases cannot change the failure.

Here is a clock implementing the schedule. Run the search as a
single discrete process publishing one schedule symbol per tick,
starting with the symbol for suffix length zero. Retain the current
phase until its search and required waiting have finished. The
search evaluates provisional oracles from the already completed
finite phase boundaries, the constant continuation and the fixed
$D$-oracle source programs. It never calls the final schedule.
Maintain a unary clock, append one symbol each tick and simulate
one transition of a work machine per tick, allowing one query to
$D$ as a transition once it has been written out. Record phase
boundaries by a snapshot of the current length and tag. To wait
through a requested length, spending that many further ticks
suffices. The work tapes, snapshots and clock through $n+1$ ticks
can be maintained in polynomial time in $n+2$ with oracle $D$ by
copying strings of at most polynomial length. Each phase uses
finitely many ticks, however large. This gives the required unary
schedule. If there are no negatives, permanent tags alone suffice.
\end{proof}

\begin{example}[A prescribed interval]\label{ex:fixed}
Let $b<t$ be any parameters, either in a nonuniform order or in
$\mathcal R(D)$. Take a finite poset $Q$ with distinct bottom and
top. Map these two points to $b,t$, and ask to embed all remaining
points as a poset between them. For a failed comparison $x\not\le y$
in $Q$ we have $x\ne\min Q$ and $y\ne\max Q$. Use the positive
diagram of $Q$ and add the ambient bottom if needed. Then every
parameter above $x$ is $t$ and the join of the parameters below
$y$ is $b$. Thus $t$ witnesses every required cut. We obtain the
embedding inside the \emph{given} interval, including when $Q$ is
a chain with just one interior point. The countable criterion gives
the same conclusion for countable $Q$ in $\D_{\rm size}$.

There is room for stronger negative requirements. For example,
for any $r\ge2$ we may require $r$ points $z_i$ strictly inside
the interval with $z_i\not\le\bigvee_{j\ne i}z_j$ for every $i$.
Use just the comparisons with the endpoints and the indicated
negatives, together with $t\not\le z_i$. Again $t$ witnesses the
cuts. An order embedding alone would not imply these nonreductions.
\end{example}

\section{Testing only the order on the names}\label{sec:decision}

We now isolate the representation hypothesis used by the algorithm.
A finite lattice is \emph{realized} if its order embeds, its bottom
goes to the specified bottom and its binary operations are actual
meets and joins of the ambient order. In an interval we require both
endpoints. A singleton in a full order simply maps to $0$.

\begin{lemma}[The least cut data]\label{lem:least}
Let $P$ be a finite poset with least element, and let $U,L\subseteq P$,
$U\ne\varnothing$. In every order embedding of $P$ into a join
semilattice with bottom preserving bottom, the cut $(U,L)$ passes if
there exist $p,q\in P$ with
\begin{equation}\label{eq:pq}
 p\le u\ (u\in U),\qquad l\le q\ (l\in L),\qquad p\not\le q.
\end{equation}
There is a single finite lattice containing $P$, preserving all
existing joins and meets, in which the converse holds for all these
cuts simultaneously. Its size is at most $2^{|P|}$.
\end{lemma}

\begin{proof}
The image of $p$ witnesses the cut, since the image of $q$ bounds
$\bigvee L$. For the converse take the Dedekind--MacNeille
completion \cite{Mac}. Write $V^\uparrow$ and $V^\downarrow$ for the
sets of common upper and common lower bounds of $V$ in $P$. The map
$V\mapsto (V^\uparrow)^\downarrow$ is extensive and monotone, and
taking this closure leaves the set of upper bounds unchanged. Hence
it is idempotent. Closed sets ordered by inclusion form a lattice
$\dm(P)$, with intersection as meet and closure of union as join.
The embedding $p\mapsto\mathord\downarrow p$ preserves existing
meets by intersection and existing joins by the description of upper
bounds, including the bounds when present. In the completion,
\[
         \bigwedge_{u\in U}\mathord\downarrow u=U^\downarrow,
 \qquad  \bigvee_{l\in L}\mathord\downarrow l=(L^\uparrow)^\downarrow.
\]
Failure of containment of the first in the second says precisely
\eqref{eq:pq}. In a lattice this failure is equivalent to passing
the cut, since the displayed meet is itself the largest candidate.
\end{proof}

The point of the lemma is monotonicity. Extra cut witnesses can help
an existential assignment. To test a universal assertion one may
therefore use the realization admitting the fewest successful cuts.
For example, for two incomparable parameters $a,c$ with bottom only,
$U=\{a,c\}$ and $L=\{0\}$ fail \eqref{eq:pq}. In a realization with
meet zero they have no nonzero common lower bound. Other realizations
can have one. A decision procedure that tests a single arbitrary
realization of the three names would miss this distinction.

\begin{theorem}[Finite test]\label{th:test}
Assume the finite cut criterion, existence of joins and bottom, absence
of a largest element, and realization of every finite lattice. The
test below decides the fragment of Theorem~\ref{th:A}. For a
nontrivial interval of such an order, realization of every nontrivial
finite lattice with both endpoints suffices for the interval version.
\end{theorem}

\begin{proof}
Name the universal variables and bottom, and every subterm built
from them that occurs in the sentence. In the interval case include
both endpoints. Universally consider preorders on this list. Discard
those in which bottom fails to be least or a specified join fails
to be the least upper bound of its operands among the names.
In an interval also require distinct endpoints and greatest top.
Quotient each remaining preorder by mutual comparability in both
directions to obtain $P$. Coincident names now have one value.

For this $P$, replace equalities by two comparisons and put the
matrix in negation normal form. Existentially select one child at
each disjunction and both at conjunctions, starting at the root.
We obtain a conjunction of signed comparisons. Regard the universal
names as parameters with the prescribed order. Apply the reachability
test of Theorem~\ref{th:cuts}, testing each full cut by
\eqref{eq:pq} when $U\ne\varnothing$. An empty $U$ passes
automatically in a full order. Require a successful selection for
every retained preorder.

For an interval $[b,t]$ add $b\le x\le t$ for every unknown, so the
full cuts have $t\in U$ and $b\in L$. One can run the ambient
criterion with ambient zero added as an auxiliary parameter. If
$b>0$, this adds no positive paths between old names and changes
no full cut, since zero is below $b$. Any ambient witness $f$ can
be replaced by $f\vee b$ inside the interval. Thus the stated
interval test uses only its own names.

Every assignment in the order yields a retained preorder. Each
successful selection works for that assignment by
Lemma~\ref{lem:least} and the cut criterion. Conversely take any
retained preorder. Realize $\dm(P)$ with the required bounds.
All specified join terms have the prescribed values since they
were joins in $P$. The full ambient cut data for nonempty $U$ are
exactly \eqref{eq:pq}, by preservation of nonempty finite meets
and of joins. The case of empty $U$ in a full order still passes,
even if $\bigvee L$ happens to be the largest \emph{represented}
element. Truth of the sentence on this tuple gives a selection
passing the test. This proves both directions.
\end{proof}

\paragraph{Complexity and scope.}
The preorder has quadratically many bits in the number of names,
which is linear in the sentence length. Each selection has polynomial
length. Preorder validity, the specified least-upper-bound tests,
transitive closure and the search over all pairs in \eqref{eq:pq}
take polynomial time. Neither a lattice nor a disjunctive normal form
is enumerated. This gives the $\Pi_2^{\rm P}$ upper bound. For hardness
start with universally then existentially quantified Boolean formulas
\cite{Stock,Wrathall}. Replace each Boolean variable $z$ by the test
$z\ne0$ on a degree variable with the same quantifier. In a nontrivial
order both truth values occur independently. The reduction already
uses equality and bottom. Negating a sentence proves the reverse-prefix
assertion. The universal-existential test also permits extra
negation-normal literals $x\not\le\bigvee Y$ as in \eqref{eq:signs},
with existential names in $Y$. We make no corresponding claim for
arbitrary positive joins of unknowns.

\paragraph{Remaining representation step.}
A nonuniform upper cone with bottom $b$ inherits the finite
criterion. Add $b\le x$ for every unknown, and observe as in the
interval argument that adjoining $b$ to a cut witness preserves
its nonreduction. This also works for empty $U$. The cone has no
largest element. For each uniform order $\mathcal R(D)$ the
criterion was proved in Proposition~\ref{prop:uniform}. It remains
to realize the requisite lattices. We first estimate the probability
of simultaneous computations in the nonuniform orders, then give
both representation arguments.

\section{Agreement and exact computation}\label{sec:entropy}

The deterministic common part of several observations is read from
a connectivity graph. This is the common-information setting of
G\'acs and K\"orner \cite{GK} and Witsenhausen \cite{Wit}.
Chernov, Muchnik, Romashchenko, Shen and Vereshchagin \cite{CMRSV}
studied a related semilattice of sequences of strings under low
conditional Kolmogorov complexity, including failure of greatest
lower bounds. Here small circuits can query other input lengths
adaptively. They must agree exactly on every input of the length
under consideration.

\subsection{An entropy estimate}

Let $\mu$ be a positive law on $M$ letters, with masses $p_u$ and
minimum mass $\alpha$. Suppose $r\ge1$ observers see deterministic
labels $X_i$ of the letter. Join two distinct letters by an edge
if some observer gives them the same label. In this subsection
assume that every pair $u,v$ is connected by a path on which every
letter has mass at least $\min(p_u,p_v)/K$, for a fixed $K\ge1$.
For a law $\nu$ on the same letters let $\nu_i,\mu_i$ denote the
induced laws of $X_i$. Write $D$ for relative entropy with natural
logarithms and $0\log 0=0$.

\begin{lemma}\label{lem:entropy}
With $\delta=[8M^3K(2+\log(1/\alpha))]^{-1}$ one has
\begin{equation}\label{eq:ent}
     \sum_{i=1}^r D(\nu_i\Vert\mu_i)
            \le (r-\delta) D(\nu\Vert\mu).
\end{equation}
For a finite product of independent letters, possibly with different
laws and observation maps, the estimate holds with any common
positive lower bound on their $\delta$'s. Observer $i$ then sees its
entire list of labels.
\end{lemma}

\begin{proof}
Set $g=\sqrt{\nu/\mu}$ and $L=\sum_i\E_\mu\Var_\mu(g\mid X_i)$.
On a fibre of $X_i$ write $a=\E_\mu(g^2\mid X_i)$. For $a>0$,
\[
 z\log(z/a)-z+a\ \ge\ (\sqrt z-\sqrt a)^2
\]
by $t\log t-t+1\ge0$ for $t=\sqrt{z/a}$. With $z=g^2$, the
conditional mean minimizes squared error. Averaging, with zero loss
on fibres where $a=0$, gives
\[
     D(\nu\Vert\mu)-D(\nu_i\Vert\mu_i)
                 \ge \E_\mu\Var_\mu(g\mid X_i).
\]
On an edge with endpoint masses at least $h$, the squared difference
of $g$ is at most $2L/h$, by using the two terms about the shared
fibre mean. Along a simple path Cauchy--Schwarz gives
\[
 (g(u)-g(v))^2\le 2M^2 K L/\min(p_u,p_v).
\]
Multiply by $p_up_v/2$ and sum. Since
$\sum_{u,v}\max(p_u,p_v)\le2M$, we get
$\Var_\mu g\le 2M^3 K L$. Finally
\[
 D(\nu\Vert\mu)\le (2+\log(1/\alpha))\E_\mu(g-1)^2
       \le 2(2+\log(1/\alpha))\Var_\mu g .
\]
For the first inequality expand $s^2\log s^2-s^2+1$ at one,
using the upper bound $4+2\log(1/\alpha)$ on its second derivative
for $0<s\le1/\sqrt\alpha$ and continuity at zero. The second follows
from $\E_\mu g^2=1$. These estimates imply \eqref{eq:ent}.

For a product reference law apply the one-coordinate inequality to
the conditional law under $\nu$ given the full past at each step.
Averaging conditional laws to condition on the observed past alone
can only decrease each observed divergence on average, by convexity.
Summing and applying the relative entropy chain rule on both sides
proves the product statement.
\end{proof}

This argument gives a quantitative form of the tensorization used
in hypercontractivity and entropy ribbons \cite[Theorem 12]{BG}. We need it for
outputs with very large ranges.

\begin{corollary}[Agreement on rare values]\label{cor:agree}
Let $F_i$ be a function of side $i$ with values in a common finite
set. For $a_{ih}=\Pr(F_i=h)$ and $T>0$,
\begin{equation}\label{eq:agree}
 \Pr(F_1=\cdots=F_r,\ a_{1,F_1}<2^{-T})\le 2^{-T\delta/r^2}.
\end{equation}
\end{corollary}

\begin{proof}
Condition the product law on agreement at a specified $h$, of
probability $b_h>0$. The divergence is $\log(1/b_h)$ and on side
$i$ it is at least $\log(1/a_{ih})$, by grouping according to the
event $F_i=h$. Lemma~\ref{lem:entropy} yields
$b_h\le(\prod_i a_{ih})^{1/(r-\delta)}$. The excess exponent over
$1/r$ is at least $\delta/r^2$. Extract this excess on the first
factor, then sum using
$\sum_h\prod_i a_{ih}^{1/r}\le1$ by H\"older's inequality.
\end{proof}

\subsection{Encoding the observations}

Fix a language $B$. At each level $n\ge1$ take a finite alphabet
of size $M_n\le(n+2)^c$ for some fixed integer $c$, and a set of
valid $n$-bit addresses given by an initial lexicographic segment.
At each address independently draw a letter of positive law $\mu_n$
on that alphabet. Different levels are independent. The laws and the
numbers of valid addresses are fixed in advance. An observation
sequence $\pi$ specifies a partition of the letters at every level.
Label each block by its least letter in a fixed numbering from zero.
The language $E_\pi$ at length $2n$ tests the proposed $n$-bit
label in the last half of its input against the actual label at the
address in the first half. Reject all invalid formats, ignoring
finitely many initial levels where labels might not fit.
The observer has the oracle
\[
                         D_\pi=B\oplus E_\pi.
\]

Order partitions by information, finer higher. Reading both labels
gives their join, the intersection of the equivalence relations.
The meet of several partitions gives the connected component of the
graph of Section~\ref{sec:entropy}. Indeed its equivalence relation
is the least equivalence containing every one of the given relations.
With polynomially many labels, the label at any address can be read
by parallel equality queries. Arbitrary functions of a fixed number
of labels and all changes in their naming are implemented by
polynomial-size lookup tables. Such lookups use constant depth with
unbounded AND and OR, or logarithmic depth with binary gates.

\subsection{From one probable table to an exact circuit}

In applications we condition on a component label at every address.
Remaining letters are independent with laws determined by level and
component. Some letters may be fixed separately. We assume that
these exceptional addresses and their values on accessible levels
fit polynomial advice. The same allowance covers a fixed finite
initial segment. A component oracle has the above format, with a
distinguished default on exceptions.

\begin{lemma}[Compilation]\label{lem:compile}
Fix an input length $m$, a budget $k$, and $s=(m+2)^k$.
Fix the conditioning data just described. Suppose a circuit of
budget $k$ using $D_\pi$ outputs a specified \emph{entire} truth
table $h$ with conditional probability at least $2^{-T}$, where
$T$ is polynomially bounded in $m$. Then $h$ can be computed
exactly from $B$ joined to the component oracle in the same model
with a fixed enlarged budget. The bound depends only on $k$, $c$
and the polynomial bounds on $T$ and the exceptional advice.
\end{lemma}

\begin{proof}
Only levels through $s$ can be queried. If some input has probability
below $2/3$ of giving the desired bit, evaluate the circuit there
in topological order, revealing the full letter at each fresh
address queried. The answer is determined by the transcript.
Given the transcript, the unrevealed letters retain their product
law, since every next query was determined by the preceding answers.
The event of obtaining $h$ implies a correct bit. Averaging over
transcripts giving that bit, some transcript increases the
conditional probability of $h$ by a factor at least $3/2$.
Fix its revealed letters permanently. There are at most
$T/\log_2(3/2)$ such steps, each fixing at most $s$ letters.
All these additional exceptional positions fit polynomial advice.
Each input now has success probability at least $2/3$.

It remains to simulate the unfixed letters with a polynomial amount
of randomness. Use the collision bound of universal hashing
\cite{CW}. Encode each level-address pair injectively by $O(s)$
bits, for example by padding the address and adjoining the level.
Choose a random binary matrix mapping these codes to $\ell$ bits,
where $H=2^\ell$ is the least power of two at least
$1000(s+2)^{c+3}$. For each of the $H$ bins choose an independent
uniform integer in $[0,H-1]$, independently of the matrix.
To sample a letter at an address use its bin integer and the
conditional law selected by its level and component. Round the
cumulative probabilities down on the grid of mesh $1/H$. The
resulting law differs in total variation by at most $(s+2)^c/H$.
All the rounded tables fit polynomial advice, even for
noncomputable laws.

For clarity, compare this procedure first to one using a fresh
independent grid integer for every distinct address, reusing it
on repeated queries. Exposure in order on a fixed input gives
total variation error at most $s(s+2)^c/H$ from rounding.
The resulting ideal grid transcript is independent of the matrix.
For any two distinct codes the probability of equal images is
$1/H$, by independent uniform matrix rows. Thus the chance of a
collision among the transcript's distinct addresses is at most
$\binom{s}{2}/H$. Equivalently, populate each previously unused bin
from the ideal grid integer on its first visit. Until a collision this
couples the two transcripts, including all adaptive queries. The sum
of the two error bounds is less than $1/15$, so a trial succeeds on
each input with probability at least $3/5$.

By the exponential tail bound for independent Bernoulli trials
\cite[Theorem 1]{Hoeffding}, the probability of a wrong majority in $d$ odd
trials is at most $\exp(-d/50)$ per input. Choose $d=O(m+1)$
making $2^m\exp(-d/50)<1$. Fix all random bits to obtain exact
answers simultaneously, as in the nonuniform simulation of
probabilistic computation \cite{Adleman}.

Finally, matrix rows are parities. In threshold depth, compute each
parity by testing every possible odd weight with threshold gates.
In binary depth use balanced XOR trees. The final majority also has
logarithmic binary depth. To see this, group summands in triples,
replacing each triple by its bitwise sum modulo two and its shifted
carry word, with constant binary depth per layer. After $O(\log d)$
layers two $O(\log d)$-bit words remain. Ripple addition and a
comparison finish at logarithmic depth. Bin lookup, exceptions and
label conversion use parallel tests. At each original oracle gate
the $B$ query and all candidate component queries are made in one
parallel oracle layer, with a selector for the tag. Thus each
replacement has constant ordinary threshold depth or
$O_k(\log(m+2))$ ordinary binary depth with constants also depending
on the advice bounds. In the logarithmic model there are at most
$k$ replacements on a path. The trials run in parallel, followed by
ordinary majority. This proves the budget assertion.
\end{proof}

\subsection{A single exceptional set for all observations}

The next lemma allows deletions, needed only in
Section~\ref{sec:noise}. For each level fix a set of letters to
delete. Use the component of the graph induced on the surviving
letters as label, with the default on deletions. Include $B$ in
the component oracle as above.

\begin{lemma}\label{lem:all}
Suppose the number of deleted addresses at level $n$ is almost surely
bounded by a polynomial in $n+2$ across levels. Fix $r$. Almost surely
the following conclusion holds simultaneously for every list of $r$
observation sequences satisfying the following hypothesis. Within
each surviving component, conditional on that component, the
$\delta$ of Lemma~\ref{lem:entropy} is eventually bounded below by
$(n+2)^{-a}$ for some integer $a\ge1$. Then the component oracle is
the greatest common lower degree in each of the three ambient orders.
\end{lemma}

\begin{proof}
Each observer can recover the component. Hardwire the deleted
positions and otherwise use that all surviving letters with the same
observed label belong to a single component.

Fix integers $a,k$ and a starting level $n_0$ for the lower bound.
For an input length $m$ consider every list of $r$ circuits of
budget $k$ and every list of partition prefixes through $s=(m+2)^k$
satisfying the stated component bounds from $n_0$ to $s$. Include
only levels with actual observations. These descriptions have length
bounded by a polynomial $q(m)$, since each partition is specified by
at most $(n+2)^c$ labels. Increase $q$ to cover delimiters and
obtain at most $2^{q(m)}$ descriptions. For each fixed description
condition on the initial levels, all deleted positions and their
letters, and all surviving component labels through $s$. The
remaining letters are independent and their common entropy bound
uses $\delta\ge(s+2)^{-a}$. If all letters are fixed the assertion
below is automatic.

Apply \eqref{eq:agree} to the \emph{whole} output tables, taking
\[
                  T=r^2(s+2)^a(q(m)+2m+3).
\]
After averaging over the conditioning and summing over descriptions,
the chance of any agreement with conditional first-side probability
below $2^{-T}$ is at most $2^{-2m-3}$. Summability and the countable
intersection over the fixed integer bounds, models and $r$ give
one probability-one event.

Now take an arbitrary common lower language $A$, and fix reductions
from each side computing it. With one budget for these finitely many
reductions, every sufficiently late input length gives an agreement
covered by the bound. The actual table of $A$ therefore satisfies
Lemma~\ref{lem:compile}. Deleted addresses on all levels through $s$
fit polynomial advice by hypothesis. After hardwiring the finite
exceptions we have $A$ below the component oracle. The union bound
was over finite descriptions only, so the choice of $A$ and the
infinite partition sequences was unrestricted.
\end{proof}

\section{Random partitions and lattice representations}\label{sec:random}

For $n\ge2$ let $b_n$ be the greatest power of two at most
$\log_2 n$. Group the $2^n$ independent bits of $R$ at length $n$
in lexicographic order into $2^n/b_n$ words of $b_n$ bits. There is
no remainder. They form independent uniform letters on an alphabet
$A_n$ of size $2^{b_n}\le n$. Use consecutive addresses starting
at zero for these words and let $P_n$ be the lattice of \emph{all}
partitions of $A_n$ in the information order. Both bounds of $P_n$
are canonical, the constant and the discrete partition.

\begin{proposition}[A reduced product]\label{prop:product}
For each fixed $B$ and almost every $R$, the map
$\pi\mapsto D_\pi$ induces a simultaneous lattice embedding
\[
                    \prod_{n\ge2}P_n\big/\mathrm{Fin}
                     \ \longrightarrow\ \D
\]
for each of the three orders $\D$. Here equality and comparison are
eventual coordinatewise equality and comparison. The map to
representative languages is continuous for the product topologies.
Binary meets and joins are ambient. The sequence with top on $S$
and bottom elsewhere represents $B\oplus R_S$.
\end{proposition}

\begin{proof}
Each bit of $D_\pi$ uses at most one coordinate of $\pi$.
Eventual comparisons and joins follow by the parallel label
lookups described above. In particular either constituent label is
recoverable from the join label, and their ordered pair determines
it in return. For meets use Lemma~\ref{lem:all} without deletions.
Within each component the conditional law is uniform on at most $n$
letters. One may take $K=1$ and
$\delta^{-1}\le8n^3(2+\log n)$. This proves the meet assertion
for every competing lower language.

For reflection suppose that at level $n$ the partition $\pi_n$ is
not below $\rho_n$. Two letters then have identical $\rho_n$ labels
but distinct $\pi_n$ labels. Even given the $\rho_n$ label, the
best expected chance of predicting the $\pi_n$ label at a single
address is at most $1-1/|A_n|$. Indeed at least one equally likely
letter must give an error. Fix a circuit at length $2n+1$ with oracle
$D_\rho$, and fix both relevant partition prefixes. Conditional on
all $\rho_n$ labels and all other accessible levels, its output
table is deterministic. A correct table determines every $\pi_n$
label by testing the candidates. The conditional letters remain
independent at different addresses. On averaging, success therefore
has probability at most
\begin{equation}\label{eq:reflect}
          (1-1/n)^{2^n/b_n}\le\exp(-2^n/n^2).
\end{equation}
For fixed budget $k$ the description length of the circuit and
accessible partitions is polynomial in $n$. A union bound followed
by summation over $n$ and a countable intersection over budgets
shows that every reduction requires eventual comparison. This deals
also with sequences selected from the realized $R$.

For the endpoint assertion, write $b_n=2^{d_n}$. A word of length
$n$ splits into an $(n-d_n)$-bit block index and a $d_n$-bit offset.
Pad the index with zeros for the observation address. On the top
levels, read the whole letter by parallel label tests and select the
desired bit by the offset. Conversely read all $b_n$ bits by adjoining
the possible offsets to a valid block index. On bottom levels the
observed label is constant. The level mask and the lengths of the
fields are advice. These operations use only wiring, comparisons
and one parallel query layer, so all three models implement both
directions. Initial exceptions are finite.
\end{proof}

\begin{example}[The five-element diamond]\label{ex:M}
For an explicit copy with bottom $B$ and top $B\oplus R$, at each
length $n\ge1$ pair the input words $w0,w1$ and write
$X(w)=R(w0)$ and $Y(w)=R(w1)$. The three middle representatives are
\[
                 B\oplus X,\qquad B\oplus Y,\qquad
                 B\oplus(X\mathbin{\mathrm{XOR}}Y).
\]
For $n\ge4$ the $b_n$-bit letters in Proposition~\ref{prop:product}
are divided into consecutive pairs of bits. The partitions reading
the vector of first bits, second bits or pairwise parities give exactly
these degrees, since the vector and its individual bits are
interconvertible by the endpoint wiring above. Any two vectors
determine the letter and attain every ordered pair of vector values.
Thus the equivalence relations of either pair generate a connected
graph. They are incomparable and their join is discrete.

In particular let $H$ be \emph{any} language reducible both to
$B\oplus X$ and to $B\oplus(X\mathbin{\mathrm{XOR}}Y)$. Its two
computations give agreements of their output tables. Here the two
vectors are independent, so the conditional component data are
constant. Outside the summable exceptions of Lemma~\ref{lem:all},
the first table has probability at least $2^{-\mathrm{poly}(m)}$.
Lemma~\ref{lem:compile} computes it exactly through $B$ alone.
The same argument applies to each of the other pairs. This proves
the claimed ambient diamond without assuming that $H$ arose from
an observation.
\end{example}

\subsection{Finite carriers with prescribed endpoints}

We use the finite partition theorem of Pudl\'ak and T\r{u}ma,
announced in \cite{PT0} and proved in \cite[Theorem 7.10]{PT}.
In its usual inclusion order on equivalences the theorem embeds
each finite lattice in the equivalences on some finite set.
We apply it to the dual lattice, then order partitions by information.
The normal-embedding theorem in the conclusions of
\cite[p.~94]{PT} also gives the following size refinement. We include a
derivation from the ordinary finite representation theorem to make
the choice of binary carrier explicit.

\begin{lemma}\label{lem:carriers}
Every nontrivial finite bounded lattice embeds preserving both bounds
in the partition lattice on $m$ elements for all sufficiently large
$m$.
\end{lemma}

\begin{proof}
Start with a finite representation by equivalence relations. Restrict
to each class of the bottom relation and there collapse the classes
of the top relation to points. Every relation is between those two,
so both intersections and connectivity by chains can be checked on
these quotients within the classes. Take the direct product of the
resulting sets, with coordinatewise equivalence for each lattice
element. Connectivity in a product is coordinatewise, since one can
change one coordinate at a time. Every failed inclusion has a
witness in some factor. This gives a faithful representation on a
set $A$ of size $h\ge2$, with the desired bounds.

Take a power $A^d$ with a word $w$ in which each symbol occurs at
least three times. The representation also works on $A^d\setminus
\{w\}$. Intersections restrict, and witnesses against inclusion can
differ at just one coordinate with another fixed away from $w$.
For connectivity consider two lifted relations $P,Q$. If either
is equality, connectivity is just the other relation. Otherwise the
$P$-class and $Q$-class of $w$ admit one-coordinate changes, available
at distinct positions. The word making both changes connects those
two neighbors by a $Q$-edge and a $P$-edge avoiding $w$. Each class
minus $w$ is a clique. This replaces any passage through the removed
word, so connectivity restricts as well.

The two sizes are $H=h^d$ and $H-1$. Take copies of either
representation, identifying one chosen point of each to a common
point. For each relation fuse the classes of this point. Intersections
are preserved since equivalence between copies requires equivalence
to the point in each copy. Connectivity is preserved since all
passages between copies use that same point, and excursions returning
to it can be omitted. Both bounds are preserved. The possible sizes
include $1+s(H-1)+t(H-2)$ for nonnegative integers $s,t$ with
$s+t>0$. For a sufficiently large target choose $s$ in
$\{0,\ldots,H-3\}$ to get the right residue modulo $H-2$, then
take the remaining multiple using $t$.
\end{proof}

\subsection{The finite uniform embedding, with a relative base}\label{sec:uniformlattice}

We give the finite case of the representation argument in
Shore and Slaman \cite[\S 3]{SS} in the partition notation used here.
This step uses no random oracle. In particular the restrictions on
the domain of the uniform order remain in force.

\begin{proposition}\label{prop:uniformlattice}
For each $D$, every finite lattice has a bottom-preserving realization
in $\mathcal R(D)$ with binary meets and joins in that order.
\end{proposition}

\begin{proof}
For a singleton use $D$. Otherwise take partitions $\pi_x$ of a fixed
finite set $A$ representing the lattice as in
Lemma~\ref{lem:carriers}, with constant bottom and discrete top.
Label blocks by fixed binary strings of one common width.
We construct a $D$-computable sequence $g(0),g(1),\ldots$ in $A$.
The language $G_x$ is the tagged union of $D$ and
\[
              \{0^j1\pi_x(g(j)):j\ge0\}.
\]
Here a partition evaluated at a point denotes its block label.
A constant number of tests recovers the label at $j$ in time
polynomial in $j+2$. Order preservation and join preservation follow
by finite recoding of the labels. The bottom is equivalent to $D$.

\paragraph{Requirements and finite computations.}
List the polynomially clocked deterministic oracle machines with
one output bit. For all appropriate elements and machines put the
following requirements in one sequence, with smaller indices having
higher priority.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $x\not\le y$, force a disagreement between $G_x$ and the
given machine using $G_y$.
\item For $z=x\wedge y$ and machines $U,V$, if
$U^{G_x}=V^{G_y}$, show that the common language reduces in
polynomial time to $G_z$.
\end{enumerate}
A disagreement on a single input persists under extensions of a
prefix once all queried indices have been settled. For (a), from
any prefix $p$ take $j=|p|$ and two letters giving the same $\pi_y$
label but different $\pi_x$ labels. Use one or the other at $j$,
with an identical fixed continuation. The oracle $G_y$ is
unchanged, while the correct answer to the tag test for one of the
two $\pi_x$ labels changes. Choose the continuation that defeats the
machine and retain a finite prefix covering all queries and $j$.

For (b), given a prefix $p$ and integer $c$, search for disagreement
between the two machines on any word of length at most $c$, over all
extensions of $p$ to length
\[
               \max\{|p|,\,1+q(c)\},
\]
where $q$ is a common increasing polynomial clock for $U,V$.
Only these indices can be queried. The search is finite relative
to $D$. If successful, the extension found settles the requirement.

Suppose the search fails. For an input of length $n\le c$ the common
answer over continuations of $p$ depends only on their $\pi_z$ labels
through index $q(n)$. In fact, two such continuations agreeing on
those labels can be connected at the relevant indices by changing
one letter at a time along a path in the union of the $\pi_x$ and
$\pi_y$ relations. No letter of $p$ need be changed. At each step
one of the two machines sees an unchanged oracle on all relevant
queries. Since the machines agree throughout, the common answer
does not change. Extending any shorter prefixes arbitrarily to the
search length justifies the use of this argument on inputs shorter
than $c$.

\paragraph{The schedule.}
Start with the empty prefix. At stage $s$, introduce requirement $s$.
Process all pending requirements in descending index order, each
using the \emph{same} prefix $p_s$ from the start of the stage.
Each proposes a finite extension by its search, or reports failure
to find one. For (b), use for $c$ the cumulative clock value at the
beginning of that search. Adopt only the proposal of highest priority
among the successes, removing just that requirement. With no
success retain $p_s$. In either case append one fixed letter at the
stage boundary to obtain $p_{s+1}$. The prefixes grow to a
$D$-computable sequence.

Use a clock that counts transitions of this construction, with
one oracle step allowed on a fully written query to $D$. Record
the clock value when a search starts. The first $n$ ticks can be
reproduced with oracle $D$ in polynomial time in $n+2$. For example
maintain a unary counter on a separate tape and record the current
integer at a search boundary. Counting one copy of the counter
as one snapshot operation still gives polynomial time for replay,
as in Proposition~\ref{prop:uniform}. All searches write their
proposals explicitly, with work on strings charged one symbol at
a time. The current stage prefix and each completed proposal
through tick $n$ therefore have length polynomial in $n+2$.
One may keep a pointer to the last successful proposal in that
stage, since this is the highest priority success processed so far.
Stage boundaries and search starts have distinct clock ticks.

Each requirement is removed at most once. For a fixed index $i$
there is thus a stage after its introduction beyond which no higher
priority requirement is ever removed. After that stage any proposal
by $i$ would be adopted, since a successful proposal of higher
priority would cause a removal of higher priority. This settles
(a). A requirement of type (b) whose two final computations agree
can never have been removed. From the indicated stage on, every
one of its searches fails.

\paragraph{Recovering a usable prefix in polynomial time.}
Fix such a permanently pending requirement of type (b). We can
hardwire the answers on inputs through the clock value of the
indicated stage, a finite constant for these two machines. On a
longer input of length $n$, use the $D$ branch of $G_z$ to replay
the first $n$ ticks. We need a prefix and an unsuccessful search
whose range includes this input. There are two possibilities.
\begin{itemize}
\item If the search for $i$ in the current stage has not started,
use $p_s$. Its search will begin at a clock value at least $n$.
\item If that search has started, all lower priority searches of
this stage have finished. Neither $i$ nor a higher priority
requirement will succeed. The highest priority proposal among
the earlier searches in the stage, or $p_s$ in their absence,
followed by the fixed letter, gives the exact prefix $p_{s+1}$
already. The next stage's search for $i$ begins after tick $n$.
\end{itemize}
At a stage boundary use the newly determined prefix. This reasoning
does not require the replay to finish a search in progress. Given
the resulting prefix, for every further $j\le q(n)$ query $G_z$ for
its label and use the first compatible letter of $A$. Simulate
$U$ on this continuation, forwarding its $D$ queries. The failed
search and the path argument give exactly the actual answer.
There are polynomially many indices and all computations after
replay have polynomial cost. This proves (b) for any competing
common language and completes the realization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:A}]
For any nontrivial finite lattice take bounded embeddings in every
sufficiently late $P_n$ by Lemma~\ref{lem:carriers}, and choose the
earlier coordinates arbitrarily. They give a bounded embedding in
the reduced product. With $B$ any representative of the bottom of a chosen upper cone,
Proposition~\ref{prop:product} realizes its operations in all three
orders above $B$ with the required bottom. A singleton maps to
bottom. Proposition~\ref{prop:uniformlattice} supplies the same
operation-preserving realizations in each $\mathcal R(D)$. Apply
Theorem~\ref{th:test} and the complexity argument following it
with the corresponding cut criterion. Taking empty bases gives
the original four orders.
\end{proof}

\subsection{Uncountable lattices and the two endpoints}

\begin{lemma}\label{lem:omega}
For every infinite $I\subseteq\{2,3,\ldots\}$ the product
$\prod_{n\in I}P_n/\mathrm{Fin}$ admits a bounded embedding of each
nontrivial bounded lattice $L$ of size at most $\aleph_1$.
\end{lemma}

\begin{proof}
Use the language of bounded lattices. Every existential sentence with
quantifier-free matrix true in $L$ is true in all sufficiently late
$P_n$. Indeed take witnesses and the finite poset of subterm values
on them, including the witnesses and the two bounds. Its completion
as in Lemma~\ref{lem:least} preserves all operations used in those
terms and both bounds. Truth of the quantifier-free matrix, including
any negations, is preserved. Now use Lemma~\ref{lem:carriers}.

Enumerate $L$ in order type at most $\omega_1$, the first uncountable
ordinal. Assign a sequence of coordinate values to each successive
element, maintaining the assertion that every true existential formula
with quantifier-free matrix on assigned parameters holds eventually
in the coordinates. The preceding paragraph starts the induction.
When adding one element, there are only countably many earlier
parameters. List all true formulas of the indicated kind involving the
new element, treating its occurrences as one free variable. Every
finite initial conjunction is feasible in every sufficiently late
coordinate, since quantifying the new element and all auxiliary
witnesses gives an existential formula on earlier parameters.
At $n\in I$ choose a value satisfying the longest feasible initial
list of length at most $n$, allowing length zero. Each fixed
requirement holds eventually. At a limit stage every finite tuple
was already assigned earlier. This proves the invariant.

In particular every operation equation and every inequality of
distinct elements holds eventually. These facts give the required
injective homomorphism in the quotient, with the constants preserved.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:B}, apart from randomness effectiveness]
Fix $R$ in the event of Proposition~\ref{prop:product}. Set
$I=(T\setminus S)\cap\{2,3,\ldots\}$. Use top on $S$, bottom off
$T$, and Lemma~\ref{lem:omega} on $I$. This inserts the product on $I$
as a sublattice between the indicated endpoint sequences. Reflection
makes them distinct, and the endpoint and ambient operation assertions
follow from the proposition. The proof uses no new exceptional events.
The interval version of Theorem~\ref{th:test} gives the common theory
and its completeness.
\end{proof}

\subsection{Effective exceptional sets}

We spell out the randomness convention because different forms of
relativization occur for Schnorr randomness \cite{MR}. A Schnorr
test relative to $B$ is a uniformly $B$-effectively open sequence
$G_j$ with measures uniformly computable relative to $B$ and at most
$2^{-j}$. Randomness means avoiding $\bigcap_jG_j$ for each such
test.

\begin{proof}[Completion of the proof of Theorem~\ref{th:B}]
For fixed integer bounds the exceptional events at each length in
Proposition~\ref{prop:product} and Lemma~\ref{lem:all} are clopen
and decidable relative to $B$. Only finitely many bits of $R$ and
of $B$ are queried by the finitely many descriptions. In the
agreement estimate take the uniform bound
$\delta^{-1}\le(n+2)^6$ at every used level, so the list of
descriptions needs no test involving real logarithms. Conditional
masses are rational and computable by enumeration. A polynomial
bound on description length is effectively obtained by listing all
nodes, wires and labels up to the budget. For example, with
$s=(m+2)^k$ and $r=2$, a bound $1000(s+2)^5$ suffices even using
unary indices for all these lists.

The agreement errors have a geometric tail. In \eqref{eq:reflect},
after the union over descriptions, the error is at most $2^{-n}$
for all sufficiently large $n$ with computable starting point.
Indeed $2^n/n^2$ eventually dominates the description polynomial
plus $n$ with an effective bound by successive ratios. For each
sequence of bad events take unions past computable cutoffs giving
tail bounds $2^{-j}$. Their measures are computable relative to $B$
by finite unions with the known remainder bounds. The resulting
tests exclude infinitely many failures for any fixed budget.
Applying this to every budget proves the assertion.
\end{proof}

\section{When a common lower degree is greatest}\label{sec:noise}

Uniform letters made every component in Section~\ref{sec:random}
easy to handle. With varying probabilities, two dense regions of
a component can be linked by very rare letters. We give a criterion
that takes account both of their relative rarity and of their
expected number in an entire table.

Keep the observation model of Section~\ref{sec:entropy}, now with
\emph{all} $N=2^n$ addresses at level $n$ valid. Fix $B$ and the
positive laws $\mu_n$ on alphabets of size $M_n\le(n+2)^c$. For
a finite nonempty list of observers use its graph on letters at
each level. For distinct connected letters put
\[
 w(u,v)=\max_{\text{paths from }u\text{ to }v}
                  \min_{\text{vertices }z\text{ on the path}} p_z,
 \qquad
 \Delta_n=\max_{u,v}
       \min\left\{2^n w(u,v),\,\frac{\min(p_u,p_v)}{w(u,v)}\right\}.
\]
Paths include both endpoints. The outer maximum uses the eligible
pairs only, with value zero if there are none.

\begin{theorem}[Varying laws]\label{th:noise}
Almost surely the following holds simultaneously for every finite
nonempty list of observation sequences and every model.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\Delta_n$ is polynomially bounded, the degrees of the
observers have a meet. Choose $P_n=(n+2)^d$ eventually bounding
$\Delta_n$. Delete letters of mass at most $P_n/2^n$. The component
of each surviving letter, with a default on deletions, together
with $B$, represents the meet.
\item Otherwise the common lower degrees have no countable cofinal
family. Given any countable list of common lower languages there is
a common lower language reducing to none of them.
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), the expected number of deleted addresses is at most
$M_nP_n$. By Markov's inequality the chance of exceeding
$(n+2)^2 M_nP_n$ is summable over $n$. Work on the event giving
polynomially many exceptions for every integer $d\ge1$.
For a pair in a surviving component, $2^n w(u,v)>P_n$.
Consequently a best path stays in the component and has masses at
least $\min(p_u,p_v)/P_n$ when $\Delta_n\le P_n$.
Conditioning on the component preserves these ratios, and the
least conditional mass is at least $2^{-n}$. Thus
$\delta^{-1}\le 8M_n^3P_n(2+n)$ suffices in
Lemma~\ref{lem:all}. Apply it for each $d$.

For (ii) fix two connected letters $u,v$ at a level, and abbreviate
\[
 M=M_n,\quad p=\min(p_u,p_v),\quad w=w(u,v),\quad
 D_*=\min\{Nw,p/w\}.
\]
We use pairs with $D_*>1$. In the subgraph on letters of mass
strictly greater than $w$, the component of $u$ excludes $v$.
Let $f$ be its indicator, zero elsewhere. Every observer can
determine $f$ from its label except possibly on letters of mass
at most $w$, because each label class is a clique.

\paragraph{Common block languages.}
Divide the addresses into consecutive blocks of size
$\lfloor1/w\rfloor$ and a possible shorter final block. There are
at most $3Nw$ blocks, since $\lfloor1/w\rfloor\ge1/(2w)$ and
$Nw\ge1$. The number $J$ of exceptional addresses in one block is a
sum of independent indicators with expectation at most $M$ and
$\E 2^J\le e^M$. There are at most $NM$ possible choices of block
and $w$ per level, since $w$ is a letter mass. Markov's inequality
and summation show that almost surely all such blocks eventually
have $J\le4M+4n+10$.

At each length choose at most one such pair and one of its blocks.
Define a language reading $f$ at addresses inside that block and
giving zero elsewhere. It reduces to every observer in all three
models, by hardwiring the two interval endpoints, a table on labels
and the polynomially many exceptions. Binary comparison uses parallel
tests of the first differing bit and the preceding prefix, followed
by a disjunction. This works even for choices made from the sample.

\paragraph{Limits of recovery through a common prefix.}
Fix budgets $k,l$ and the number $r$ of observers. Suppose that $H$
is computed from each observer with budget $k$. Every length-$n$
circuit of budget $l$ through $H$ uses only its prefix through length
$s=(n+2)^l$. A description of the $r$ lists of circuits computing
this prefix and their accessible partitions has polynomial length
in $n$. Include $u,v$ and a simple path attaining $w$.
Let $q(n)$ be a polynomial such that there are at most $2^{q(n)}$
descriptions and at most $2^{q(n)}$ possible budget-$l$ block
circuits. We may use unrestricted polynomial size here, allowing
a fixed polynomial increase for ordinary threshold gates.

For each description we bound the probability that the $r$ output
prefixes coincide and \emph{every} block can be recovered through
the resulting prefix by its own budget-$l$ circuit. Add auxiliary
marks at level $n$. Independently at each address, conditional on
its letter, mark with probability equal to a retained mass divided
by its original mass. Retain mass $p$ at each endpoint of the path,
$w$ at each internal vertex, and zero elsewhere. The total marking
probability $Z$ lies in $[2p,Mp]$. With probability at least
$1-\exp(-Np/4)$ there are at least $Np$ marks. Indeed the count
has mean $NZ\ge2Np$, and applying Markov's inequality to two to
the negative count gives the bound
$2^{Np}(1-Z/2)^N\le e^{-Np/4}$.

Condition on the marks, all unmarked letters and other accessible
levels. The marked letters are independent with support on the
path. Their minimum mass is at least $w/Z\ge1/N$ and each endpoint
has mass at least $1/M$. The path condition holds with $K=p/w$.
Apply \eqref{eq:agree} to the \emph{output prefixes} with
\[
          T=8r^2 M^3 (p/w)(2+n)(q(n)+2n+5).
\]
Outside conditional probability $2^{-q(n)-2n-5}$, agreement forces
the first prefix into a list of at most $2^T$ possibilities, the
prefixes of conditional mass at least $2^{-T}$. This list depends
only on the conditioning data and the description.

For any fixed candidate prefix and choice of one circuit per block
the predictions at all addresses are fixed. On the marked addresses
the correct values of $f$ are independent with both bit probabilities
at least $1/M$. For at least $Np$ marks the probability of complete
success for any such choices is bounded by
\begin{equation}\label{eq:union}
           2^{T+3Nw q(n)}\exp(-Np/M).
\end{equation}
There is a polynomial $P(n)$, depending only on the fixed bounds,
such that if $D_*>P(n)$ then \eqref{eq:union} and the small-mark
error are each at most $2^{-q(n)-2n-5}$. Indeed
\[
 \frac{Np/M}{p/w}=\frac{Nw}{M},\qquad
 \frac{Np/M}{Nw}=\frac{p}{Mw},\qquad Np\ge D_*^2.
\]
Both ratios are at least $D_*/M$, so choosing $P$ larger than a
fixed polynomial multiple of $M$ absorbs all positive terms in the
exponent. Averaging removes the auxiliary marks, since the event of
prefix agreement and recoverability depends only on the original
sample. The sum over descriptions is at most $3\cdot2^{-2n-5}$.
This is summable. Intersect the resulting probability-one events
over the integer budgets and list sizes.

\paragraph{Diagonal choice.}
If $\Delta_n$ lacks a polynomial bound it exceeds every fixed
polynomial at arbitrarily late levels. Given a countable list of
common languages, schedule each member with every proposed reduction
budget $l$. For that member fix a budget $k$ for its reductions from
the observers. At a fresh sufficiently late level with
$\Delta_n>P(n)$ take a maximizing pair. The actual prefix reductions
agree, so at least one block fails recovery through the member at
budget $l$. Choose that block. Leave unscheduled levels empty. The
common block language so obtained defeats every listed member and
budget. This proves (ii).
\end{proof}

\begin{corollary}[Two noisy copies]\label{cor:noise}
Let one observer see independent fair bits and a second their copies
independently flipped with probability $\epsilon_n\in[0,1/2]$ at
level $n$. Include $B$ for each. Almost surely a meet exists exactly
when
\[
              \min\{2^n\epsilon_n,\ 1/\epsilon_n\}
\]
is polynomially bounded, with $1/0=+\infty$. In that case the meet
is the first table restricted to lengths with
$\epsilon_n\le2^{-n/2}$, joined to $B$. Otherwise common lower
degrees have no countable cofinal family.
\end{corollary}

\begin{proof}
For positive noise the graph on pairs of bits is a square, adjacent
by agreement on one coordinate. The two diagonal letters have mass
$(1-\epsilon_n)/2$ and communicate through mass $\epsilon_n/2$.
All other pairs contribute at most one to $\Delta_n$. At zero noise
the two positive letters are disconnected. This proves the stated
criterion up to absolute factors.

On the small-noise lengths the criterion bounds the expected
number of flips polynomially. Delete the off-diagonal letters by
choosing $P_n$ sufficiently large. The remaining labels record the
first bit, up to polynomially many exceptions almost surely. On
the other lengths $\epsilon_n$ is bounded below by an inverse
polynomial, so eventually all letters survive and the graph is
connected. Testing a bit directly and testing a proposed label are
interconvertible by a constant number of queries.
\end{proof}

For instance, a fixed positive noise rate gives meet $B$ almost
surely, whereas $\epsilon_n=2^{-n/2}$ for $n\ge2$ gives no meet.
The support graph is connected in both cases. The amount of mass
connecting its two diagonal letters accounts for the difference.

\section{Prescribing which meets exist}\label{sec:marks}

The distinction in Theorem~\ref{th:noise} allows an independent
test of meet existence on each finite antichain, even in the
presence of join equations. We now consider a different language
from Theorem~\ref{th:A}. It allows unrestricted binary joins and,
for each $j\ge2$, a predicate $M_j$ saying that the listed $j$
arguments have a greatest common lower bound. There are no named
constants in this section.

\begin{theorem}\label{th:prescribe}
Fix $B$. Almost surely, simultaneously in every interval of
Theorem~\ref{th:B}, every nonempty join-semilattice $L$ of cardinality
at most $\aleph_1$ admits the following representation. Mark an
arbitrary collection of its finite antichains of size at least two.
There are languages $X_a$, strictly between the given endpoints,
forming a join-embedding of $L$ in all three orders. For each
nonempty finite antichain $A$ put
\[
                  I_A=\{d:d\le X_a\text{ for all }a\in A\}.
\]
For an unmarked $A$ this ideal has a greatest element with the
same representative in all three orders. For a marked $A$ it has
no countable cofinal family. For all such antichains,
\begin{equation}\label{eq:ideal}
         I_A\subseteq I_C\quad\Longleftrightarrow\quad
           (\forall c\in C)(\exists a\in A)\ a\le c .
\end{equation}
These statements hold in the full orders and relative to the
intervals.
\end{theorem}

An embedding here preserves nonempty joins. It can destroy a meet
that exists in the abstract semilattice. This freedom contrasts
with the preservation of all binary lattice operations in
Theorem~\ref{th:B}.

\subsection{A finite construction}

\begin{lemma}\label{lem:gadget}
For a finite join-semilattice $F$ and an antichain
$A=\{a_1,\ldots,a_r\}$, $r\ge2$, there is a finite set of letters
designated heavy or light, with equivalences $E_x$ for $x\in F$,
such that
\[
                        E_{x\vee y}=E_x\cap E_y .
\]
For a nonempty antichain $C$ form the graph joining letters
equivalent for at least one $c\in C$. Deleting all light letters
disconnects some previously connected heavy pair exactly when
$C=A$.
\end{lemma}

\begin{proof}
Take internally disjoint paths between two terminals $s,t$. On the
first path the labels of the edges are four repetitions of
$a_1,\ldots,a_r$. Its internal vertices are the only light letters.
For each maximal $b$ outside the upward closure
$\uparrow A=\{x:(\exists a\in A)\ a\le x\}$, add a path with
four repetitions of $a_1,\ldots,a_r,b$. All vertices are letters.
For $x\in F$ let $E_x$ be connectivity using edges whose labels
dominate $x$.

Call $x$ central if $x\le a_i$ for every $i$. A noncentral $x$
misses at least one edge per period on each path. Any two distinct
$E_x$-equivalent letters are therefore connected by a simple route
of length at most $2r$, since a run has length at most $r$ and a
route can cross at most one terminal. The entire graph admits at
most one such short route for a fixed pair, since every cycle has
length greater than $4r$.

If $x,y$ are both noncentral and a pair is equivalent for both,
their short routes coincide. If $x$ is noncentral and $y$ central,
the only edges missing for $y$ are the four copies of $b$ on
certain paths. Should the short $x$-route traverse one such edge,
its symmetric difference with a $y$-route would include that entire
path, by even degree at every internal vertex. The $x$-route would
then contain all four copies, impossible by their span. Thus in
either case every edge on the short route dominates $x\vee y$.

When both $x,y$ are central so is $x\vee y$. Collapse the entire
first path to one point. Each remaining path is a loop at this
point. For either element it is wholly connected or cut at the
four copies of $b$. Within one loop intersection gives the cut
partition if either cuts, precisely the rule for $x\vee y$.
Across loops equivalence requires that both letters reach the
common point, so the same rule applies. This proves the claimed
identity, as the reverse inclusion follows from order.

If $C$ contains a central element, all light letters are equivalent
to both terminals for that element. Any heavy letter equivalent to
a light one under some $E_c$ reaches a terminal under the same
$E_c$, since paths enter the first path via a terminal. The two
terminals remain equivalent after deleting light letters, so heavy
connectivity cannot change. If $C$ has no central element, connectivity
is exactly by edges labelled in $\uparrow C$, both before and after
deletion. Indeed each equivalence between heavy letters has a short
route which cannot traverse the first path. Deletion changes
connectivity precisely if all $a_i$ are in $\uparrow C$ and none of
the listed $b$ are. By maximality these conditions say
$\uparrow A=\uparrow C$. Taking minimal elements gives $A=C$,
and $A$ itself has no central member.
\end{proof}

\subsection{Two masses inside the given interval}

Choose a parity $e\in\{0,1\}$ with infinitely many active levels
$n$, meaning $2n+e\in T\setminus S$. Set $h=2^{\lfloor\log_2 n\rfloor}$.
At each large active $n$ take the first $2h\cdot 2^n$ bits of $R$
at length $2n+e$ in consecutive blocks of $2h$ bits. The first
$\log_2 h$ bits give a uniform index, and the next $\lfloor n/2\rfloor$
bits designate the letter light exactly when all are zero. There
are $h$ letters of each kind with individual masses
\[
     p_H=(1-2^{-\lfloor n/2\rfloor})/h,\qquad
     p_L=2^{-\lfloor n/2\rfloor}/h .
\]
The bits fit for large $n$, and $2h$ is a power of two, so address
conversion uses just padding and concatenation. The observations
have base $B\oplus R_S$ and are constant at inactive levels.
Every observer reduces to $B\oplus R_T$ by parallel queries.

For these laws the quantity $\Delta_n$ of Theorem~\ref{th:noise}
is at most one unless some connected heavy pair is disconnected
on deletion of the light letters. A pair involving a light letter
has ratio one, as does a heavy pair connected through heavy letters.
In the remaining case $\Delta_n$ equals
$\min\{2^np_L,p_H/p_L\}$, which exceeds every polynomial eventually.
Consequently the meet fails exactly when the deletion changes heavy
connectivity at infinitely many active levels.

We justify simultaneity here, since the base now depends on $R$.
In every finite probability estimate of Theorem~\ref{th:noise}
fix the relevant mask prefixes and the parity \emph{before}
conditioning. Include those prefixes in the descriptions counted
by $q$ there and in Lemma~\ref{lem:all}. Their lengths are
polynomially bounded by the query budgets, also when computing
the whole prefix of a proposed common language. For agreement
condition additionally on the accessible base data. The active
letters remain independent since no active raw length belongs to
$S$. Inactive levels need no random data. For the block estimate
condition on other raw lengths, with no base access to the active
one. The concentration estimate for exceptions is already uniform
over blocks and uses only the one level, for either of two parities.
Thus the same summable bounds hold with the enlarged $q$, and
compilation just forwards base queries. This proves the assertion
simultaneously for all masks, even those selected afterwards.

We also use a uniform separation observation. At an active level
no fixed-budget circuit supplied with the base and a fixed finite
list of observers all identifying a given heavy pair can eventually
recover the entire table indicating the first letter of that pair.
More precisely, almost surely all sufficiently late active levels
defeat every such description at the given budget and list size.
Condition on all other raw lengths and reveal the letters at this
level except for the distinction within the pair. If $K$ positions
take values in the pair, the probability of success is at most
$2^{-K}$, since the oracles hide those fair choices. Its average is
$(1-p_H)^{2^n}$. This remains summable after the union over
$2^{\mathrm{poly}(n)}$ descriptions including pairs, partitions,
masks and circuits. The same bound holds for any specified indicator
separating the two letters and also with no observers beyond the
base. Include the polynomial-size indicator table in the description.

\begin{proof}[Proof of Theorem~\ref{th:prescribe}]
For a finite marked $F$, combine disjoint copies of
Lemma~\ref{lem:gadget} for each marked antichain, keeping different
copies separate for every relation. For each $b\in F$ add a heavy
pair identified by $E_x$ exactly when $x\le b$. Add one further
heavy pair identified by everyone. These additions preserve the
intersection rule and do not change the deletion test. Unused
letters are singletons.

There is a sequence of finite marked join-semilattices $F_i$
eventually containing each given finite marked one as an induced
copy. Enumerate their isomorphism types, take disjoint copies of
the first $i$, append a new top to serve as the join across
copies, and inherit just the marks within each copy. Regard the marks
as symmetric relations of each arity, false on repetitions and
non-antichains. At every sufficiently late active level $n$ use the
construction for $F_{i(n)}$ with $i(n)\to\infty$ slowly enough to
fit both supplies of letters. This is possible since every fixed
finite construction eventually fits.

Assign each $a\in L$ a sequence $a(n)\in F_{i(n)}$ preserving
each fixed finite diagram eventually, including negated relations.
Indeed the induction of Lemma~\ref{lem:omega} applies in this
countable language. At the empty stage finitely many witnesses
generate a finite join-semilattice with induced marks, hence give
a copy in every sufficiently late factor. At each successor stage
the countably many true existential requirements on the new element
are eventually feasible in each finite conjunction. Satisfy the
longest feasible initial list of size at most $n$ and pass through
limits on finite tuples as before.

Use observation $E_{a(n)}$ for $X_a$, with the stated common base.
The intersection rule gives join preservation by polynomial label
lookup. The two-mass test gives exactly the marked failures, with
the claimed statements on cofinality and the representatives of
successful meets. To prove \eqref{eq:ideal}, suppose some $c\in C$
dominates no $a\in A$. At each late active level use the heavy pair
assigned to $b=c(n)$. Every $a(n)$ for $a\in A$ eventually sees its
two letters as separate singletons. The first-letter indicator,
zero off these levels and joined with the base, is below every
$X_a$ but fails to reduce to $X_c$ by the uniform separation
observation. The converse follows by transitivity. Singletons give
order reflection. Each $X_a$ computes membership in the special
pair identified by everyone, which the base cannot compute by
separating a member from a heavy letter of a different pair.
The upper endpoint computes the indicator of the first letter
of the special pair on every active level. It does not reduce to $X_a$
by the same separation bound. This proves strictness. Finally joining
any common lower bound with the lower endpoint keeps it common
and preserves nonreductions. This gives the relative assertions.
\end{proof}

\begin{corollary}\label{cor:one}
The three full orders and the intervals of
Theorem~\ref{th:prescribe} have the same existential theory in
$\le,=,\vee,(M_j)_{j\ge2}$, without constants. It is
$\mathrm{NP}$-complete. The universal theory is
$\mathrm{coNP}$-complete.
\end{corollary}

\begin{proof}
Guess a preorder on all subterms of the matrix, require each
displayed join to be the least upper bound in its quotient $P$,
and guess a bit on each antichain used by a predicate after removing
repetitions and nonminimal arguments. Equal antichains must get
equal bits, and singletons get true. Evaluate the matrix. This
polynomial test is necessary. For sufficiency $\dm(P)$ embeds the
names and preserves all the specified joins. Regard this finite
lattice as a join-semilattice, marking exactly the antichains assigned
false. Theorem~\ref{th:prescribe} realizes the guesses. In particular
one need never enumerate the completion. Boolean satisfiability
reduces to this problem by replacing each variable by equality of
its own pair of existentially quantified names. Negation gives the
universal result.
\end{proof}

\subsection{Continuous families of generators}

There is also a version with continuum many generators, without
any set-theoretic hypothesis on the continuum. Let $K=2^{\N}$ with
the product topology and let $L$ be the nonempty finite subsets of
$K$ under union. A \emph{pattern} on $k$ places is an antichain of
at least two nonempty subsets of $\{1,\ldots,k\}$ whose union uses
all $k$ places. A pattern and an ordered tuple of distinct points
of $K$ specify an antichain of $L$.

\begin{corollary}\label{cor:cantor}
In the same probability-one event, the conclusions of
Theorem~\ref{th:prescribe} hold for this $L$ whenever, for each
pattern, the tuples defining marked antichains form a $G_\delta$
set in the space of distinct tuples. One can make
$t\mapsto X_{\{t\}}$ continuous. Within the two-mass construction
with continuous partition choices this topological condition is
necessary as well.
\end{corollary}

\begin{proof}
Use the active levels of Section~\ref{sec:marks}. For each pattern
express its marked tuples as the intersection of decreasing relatively
open sets $U_j$, $j\ge1$. For each $j$ partition $U_j$ into rectangles
as follows. For a tuple choose the first common prefix depth
$d\ge k+j$ such that the coordinate cylinders are disjoint and their
product is contained in $U_j$. Openness gives such a depth.
Every point of the resulting rectangle makes the same choice, so
the rectangles are disjoint. In total only finitely many requests
occur at bounded depth.

Reserve infinitely many active levels for later use. Give each
rectangle a different remaining active level large enough for the
following finite construction. Take $F$ to be all nonempty subsets
of the depth-$d$ cylinders under union. Mark just the antichain
specified by the pattern on the rectangle's coordinate cylinders.
At this level use the construction in the proof of
Theorem~\ref{th:prescribe}, including all its heavy pairs. On the
reserved levels do the same with no marks and with depths tending
to infinity, choosing the depths slowly enough for the constructions
to fit. This can be done by first taking an infinite subsequence
of reserved levels, one for each increasing depth. Leave all unused
levels constant.

A finite set of points uses the element of $F$ given by the set
of its occupied cylinders. This respects unions, and the partition
for a singleton is locally constant at each level, giving continuity.
For any fixed finite collection of points the cylinders eventually
distinguish them at all used levels. A marked antichain then triggers
the deletion test infinitely often by its rectangles, one for each
sufficiently late $j$. An unmarked antichain can trigger only finitely
often. Indeed there are only finitely many orderings of its points
and corresponding patterns. For each such ordering the tuple lies
outside all sufficiently late $U_j$ and in at most one rectangle
for each remaining $j$. Equality of the target antichain forces
the same set of occupied cylinders, since the pattern uses every
place. This excludes accidental triggers involving extra points.
The reserved levels with their heavy pairs give strictness and
\eqref{eq:ideal} by the same separation argument.

Conversely, for a fixed pattern and continuous choices into the
finite partition set at each level, the test for changed connectivity
is clopen on distinct tuples. Its occurrence at infinitely many
levels is a countable intersection of open sets.
\end{proof}

\section{Keeping both endpoints and the values of partial meets}\label{sec:partial}

Section~\ref{sec:marks} allows arbitrary meet-existence patterns
on a join-subsemilattice lying strictly between the endpoints.
We now prescribe the \emph{values} of existing meets, too. A second
difficulty arises at the top endpoint. A small partition alphabet
with a rare symbol is easy to sample from many random bits. That
procedure usually loses information, whereas the top degree must
recover all the bits. We give a coding with an exactly invertible
top.

Call an embedding of bounded posets \emph{operation preserving} if
it preserves both endpoints and every existing nonempty finite
join and meet. Missing nonempty finite joins cannot stay missing
in a degree interval. We will additionally preserve the absence of
each missing nonempty finite meet, in a strong form.

\begin{theorem}\label{th:posets}
Fix $B$. Almost surely all the intervals of Theorem~\ref{th:B}
admit every nontrivial bounded poset $Q$ of size at most $\aleph_1$
by an operation-preserving embedding. Each finite nonempty family
without a meet in $Q$ has an image whose common lower bounds have
no countable cofinal subset. The same languages work in the three
orders and the assertions on operations and common lower bounds
hold in the full orders as well.
\end{theorem}

\subsection{Which finite diagrams force a meet?}

A finite table consists of a finite poset $P$ with distinct endpoints
and a list $\mathcal E$ of true equations $\bigwedge A=c$ in $P$
for nonempty $A\subseteq P$. We need not list all true meet
equations. An upset $U$ is closed when for each listed equation
$A\subseteq U$ implies $c\in U$. For nonempty $A$ write
$\langle A\rangle$ for the smallest closed upset containing $A$.
It can be found by alternating upward closure with insertions
from the list until no point is added.

The nonempty closed upsets form a lattice $K$ in reverse inclusion.
Each contains $1_P$, so even intersections of two are nonempty.
Join is intersection and meet is closure of union. Each principal
upset $\bar x=\uparrow x$ is closed, since $x$ below every member
of $A$ implies $x\le c$ in a true equation. The map
$x\mapsto\bar x$ is an order embedding taking the endpoints to the
endpoints and preserving all existing joins by intersection.
For a listed equation $\langle A\rangle=\bar c$, by closure and
the fact that $\bar c$ itself is a closed upset containing $A$.

\begin{lemma}[Trace of a lower bound]\label{lem:trace}
Suppose $P$ is an induced subposet of an order $Q$ where the listed
equations are still true. If $\langle A\rangle=\bar c$, then
$c=\bigwedge A$ in $Q$.
\end{lemma}

\begin{proof}
The point $c$ is below $A$. For any lower bound $d$ of $A$ in
$Q$, the trace $\{x\in P:d\le x\}$ is a closed upset containing
$A$, hence contains $c$. Therefore $d\le c$.
\end{proof}

\begin{example}\label{ex:closure}
Take the four-element Boolean lattice with atoms $a,b$, temporarily
regarded as an order. With the list empty the closure of $\{a,b\}$
is $\{a,b,1\}$, which is nonprincipal. The two atoms may therefore
have additional common lower bounds in a larger order, despite
having meet zero among these four names. For instance insert an
increasing chain with no maximum strictly above zero and below both
atoms. Their join remains one and the meet disappears. Listing
$a\wedge b=0$ instead forces the closure to be all four points.
Even unlisted meets can be forced. If $a\wedge b=c$ and
$c\wedge d=e$ are listed, the closure of $\{a,b,d\}$ contains $e$
and is exactly $\uparrow e$. This distinction matters when a table
samples a larger structure.
\end{example}

\subsection{Two partition calculations on the same set}

\begin{lemma}\label{lem:experiment}
For each table there is a finite list of experiments. An experiment
consists of a finite set $V$, a nonempty subset $H$ of heavy points
and an equivalence $E_p$ on $V$ for each $p\in K$. In each experiment
$E$ preserves joins by intersection and meets by connectivity. The
bottom equivalence is universal and the top equivalence is equality.
For $A\subseteq P$ nonempty put $p=\langle A\rangle$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On $V$ the equivalences $E_{\bar x}$, $x\in A$, generate
$E_p$. If $p$ is principal, restricting all edges first to $H$
generates precisely $E_p$ restricted to $H$.
\item If $p$ is nonprincipal, in some experiment two heavy points
in one $E_p$-class become disconnected upon restriction to $H$.
\item Each $x\not\le y$ in $P$ is witnessed in some experiment
by two heavy points identified by $E_{\bar y}$ and separated by
$E_{\bar x}$.
\end{enumerate}
In each experiment, for every sufficiently large $h$, the sizes of
$H$ and of $V\setminus H$ can both be made $2^h$.
\end{lemma}

\begin{proof}
Split each nonprincipal $p\in K$ into two consecutive elements
$p^-<p^+$, writing $p^-=p^+$ at principal elements. Keep all
comparisons between distinct originals. The resulting order $D'$
is a lattice. Incomparable originals have join the lower copy of
their join and meet the upper copy of their meet. For comparable
elements one uses the actual larger and smaller elements. Thus
$f(p)=p^-$ preserves joins, and for every nonempty $A\subseteq P$,
\[
       \bigwedge_{x\in A}f(\bar x)=p^+,\qquad
       f\left(\bigwedge_{x\in A}\bar x\right)=p^-,
       \qquad p=\langle A\rangle .
\]
Indeed a nonprincipal meet is strictly below every principal
operand, so its upper copy is a lower bound.

Make a lattice $M$ with disjoint lower and upper layers $K,D'$.
Across the layers put $p\le d$ exactly when $f(p)\le d$, with
$p\in K$ and $d\in D'$. Both layers are sublattices. Lower joins
persist because $f$ preserves them, and an upper meet dominates
every lower-layer lower bound by the rule for comparisons.
The other two internal operations are immediate. The mixed join
is $f(p)\vee d$ upstairs. The mixed meet is the greatest $q\le p$
with $f(q)\le d$ downstairs. Such points contain the bottom and are
closed under joins. Writing $e$ for the bottom of $D'$ gives
$p\vee e=f(p)$ in $M$.

Represent $M$ faithfully by partitions using
Lemma~\ref{lem:carriers}, writing the equivalences as $E$.
In turn take every $E_e$-class as the heavy set. On the whole
carrier the connectivity of the name equivalences is $E_p$. The
relation so obtained between pairs in the same heavy class,
taken over all classes, is
\[
                         E_p\cap E_e=E_{p^-}.
\]
In the opposite order, first intersect each edge relation with
$E_e$ and then take connectivity. The resulting equivalence is
$E_{p^+}$ by the first displayed identity in the proof. Every path
in this second calculation stays in one $E_e$-class. The two answers
agree for principal $p$ and differ somewhere for nonprincipal $p$.
Include also the experiment with the whole carrier heavy to witness
every failed comparison. In this extra experiment (i) is automatic.

Use only the equivalences indexed by $K$ from now on. Collapse the
classes of $E_{1_K}$ to points, taking the image of $H$ for the new
heavy set. All remaining equivalences contain the one collapsed.
A path of classes lifts with any choice of representatives, and
if every class meets $H$ one may choose heavy representatives.
Hence neither the preceding witnesses nor the connectivity
conditions are lost. The bottom is already constant and the
top is now discrete.

Finally attach at one heavy point an endpoint-preserving
representation of $K$ with all new points heavy, and another with
all new points light. The one-point gluing of
Lemma~\ref{lem:carriers} preserves both operations. The heavy part
of the first attachment satisfies (i) because it is an entire
representation. Every excursion into a new piece can be routed
through the single junction, so old heavy disconnections persist.
The sizes of the two attached representations can be independently
chosen to add $2^h-|H|$ and $2^h-|V\setminus H|$ new points for all
sufficiently large $h$, again by Lemma~\ref{lem:carriers}.
\end{proof}

\subsection{An invertible encoding at every active length}

Fix the masks $S,T$ for the description of the construction.
Call $n\in T\setminus S$ active. At an active length we will use
all $2^n$ raw bits of $R$ and supply the base $B\oplus R_S$ to
every observer. Take a faithful bounded partition representation
$F_p$ of $K$ on a set $A_0$ of size $a=2^b\ge2$ by
Lemma~\ref{lem:carriers}. For each experiment in
Lemma~\ref{lem:experiment} prepare variants for $b$ consecutive
values of $h$, covering all residues modulo $b$. Write
$L=V\setminus H$.

Let $m$ be the greatest power of two at most $n/4$ and put
$N=2^n/m$. Use the variant with $h\equiv m\pmod b$ and put
$r=(m-h)/b$. Use only levels sufficiently late that
\[
       a,|V|\le\log_2 n,\qquad r\ge3a .
\]
At such levels $\lfloor r/a\rfloor$ grows faster than $\log n$
uniformly over the allowed choices. Indeed $m>n/8$,
$h\le\log_2\log_2 n$ and $b\le\log_2\log_2 n$.
Choose distinct words $w,t_0\in A_0^r$, each containing every
letter at least $\lfloor r/a\rfloor$ times, by cycling through
the alphabet from different starting points. Put
\[
     W_0=A_0^r\setminus\{w\},\qquad
     Z=(H\times W_0)\ \cup\ (L\times\{t_0\}).
\]
Then $|Z|=2^h(2^{br}-1)+2^h=2^m$. Read the $N$ consecutive
$m$-bit blocks of $R$ as independent uniform letters of $Z$.
The initial $h$ bits select an index. If the remaining word is
$w$, use this index in $L$ with word $t_0$. Otherwise use the
index in $H$ with the supplied word. The reverse map uses $w$
exactly for light first coordinates.

The observation for $p\in K$ reads the $E_p$ label of the first
coordinate and the $r$ separate $F_p$ labels of the word. Use
$h+1$ bits for the former and $b$ bits per latter label, giving
$m+1$ bits altogether. The observation language takes queries of
length $3n$, with an $n$-bit address in $[0,N-1]$ and a $2n$-bit
field specifying a bit index of the label. Unused addresses,
indices, formats and inactive levels return zero. Adjoin the base
by a tag as before. The large index field keeps lengths distinct
and requires only a comparison with small fixed indices.

The bottom observation is constant. From the top one recovers each
raw bit by the inverse map and a block offset, since $m$ is a
power of two. Conversely the label is available by querying a
whole block in parallel. Order and join recoding operate separately
on fields by small tables, since the intersection rule holds on
each factor and remains true on restriction to $Z$. The observation
for $p\vee q$ and the two observations for $p,q$ thus determine one
another. These operations have a common polynomial size bound and
constant threshold or logarithmic binary depth, with one parallel
layer of queries for fields of a given observation. The bound is
independent of the finite table. Nested tags add at most a fixed
amount of overhead.

\subsection{Connectivity and variance for a principal result}

Fix a list $x_1,\ldots,x_j$ from the finite table and put
$p=\langle\{x_1,\ldots,x_j\}\rangle$. The observation for $p$
is a function of each of their observations. Consider a nonempty
class $C$ of its label. For a class $V'$ of $E_p$ set
$H'=H\cap V'$, $L'=L\cap V'$. Let $W$ be the product of the
specified $r$ classes of $F_p$, and put $W'=W\setminus\{w\}$.
Then
\begin{equation}\label{eq:shape}
        C=(H'\times W')\ \cup\
             \bigl(L'\times(\{t_0\}\cap W)\bigr).
\end{equation}
Use edges that change just one coordinate, within an equivalence
of one of the $j$ observers. They are actual edges in the union
of the observation equivalences.

The word box $W$ has diameter at most $ra$ using these edges,
by changing one coordinate at a time. If $w$ is in $W$, the
neighbors of $w$ remain mutually connected in $W'$ by paths of
length at most four. Two changes in distinct coordinates can use
their simultaneous change as an intermediate vertex. For two
changes in the same coordinate, use an auxiliary change at another
occurrence of the original symbol of $w$. That occurrence has
the same $F_p$ class, so the same change is possible. Route each
neighbor to this auxiliary neighbor in two steps. Thus whenever
$W'$ is nonempty its diameter is at most $ra+4$.

For principal $p$, $H'$ is connected if nonempty by
Lemma~\ref{lem:experiment}(i). Hence the heavy rectangle in
\eqref{eq:shape} is connected when present. At $t_0$ the entire
first-coordinate class $V'$ is available, so its light points
attach to the rectangle or form the whole class when no heavy
points are available. In particular $C$ is connected. Even for
nonprincipal $p$, a class with $t_0\in W$ is connected. Move the
word to $t_0$ first, use connectivity on $V'$, and move back.
Its diameter is at most $2(ra+4)+|V|$.

A polynomial diameter bound alone can lose a factor exponential
in $n$ when $|C|$ is large. For principal $p$ the rectangle gives
a stronger estimate.

\begin{lemma}\label{lem:var}
On the uniform law of $C$ for a principal $p$, with observer
labels $Y_i$, one has
\[
        \Var_C g\le (n+2)^{18}
                    \sum_{i=1}^j \E_C\Var_C(g\mid Y_i)
\]
at all sufficiently large levels, uniformly over the experiments.
Consequently \eqref{eq:ent} holds there with
$\delta=(n+2)^{-21}$.
\end{lemma}

\begin{proof}
For a vertex set $D_0$ let $S(D_0)$ denote the sum of squared
deviations from its mean, and $J(D_0)$ the sum of squared differences
over the undirected single-coordinate edges within it. Write
$d=|V|+ra\le(n+2)^2$ for a degree bound. Assign each edge to
one observer whose fibre contains it. Subtract the common fibre
mean from both endpoint values. Each vertex is used at most $d$
times, so
\begin{equation}\label{eq:energy}
         J(C)\le 2d|C|\sum_i\E_C\Var_C(g\mid Y_i).
\end{equation}

For a connected factor on $v$ points,
$S\le v^2J$. Indeed $S$ is the sum of ordered pair differences
squared divided by $2v$, and each squared difference is at most
$vJ$ by Cauchy--Schwarz along a simple path. In a product of
connected factors of size at most $n$ the corresponding bound
is $S\le n^2J$ using the product edges. To see this, expose
independent uniform coordinates in order and take conditional means
of $g$ along this filtration. The mean-zero increments are pairwise
orthogonal by conditioning on the earlier history. In the increment
for coordinate $i$ the later coordinates have been averaged out.
Jensen's inequality bounds its mean square by the mean variance
in coordinate $i$ with all others fixed, using independence.
Sum these bounds, apply the factor inequality on every line,
and multiply by the product cardinality.

Suppose the heavy rectangle $D_0=H'\times W'$ is nonempty. If
$w\in W$, choose a neighbor $u$ of $w$ in $W'$, possible by
connectedness of $W$. Extend $g$ to the full rectangle by copying
$g(v,u)$ at $(v,w)$ for every $v\in H'$. Each restored edge in the
first coordinate copies an available edge. In a word coordinate its
squared difference is at most $4J(D_0)$ by the four-step detour.
At most $|H'|d$ edges have been restored. Since the mean minimizes
the sum of squared deviations, restricting back to $D_0$ gives
\[
             S(D_0)\le n^2(1+4|H'|d)\,J(D_0).
\]
This also bounds the case without a hole.

If light points occur, compare each to one chosen heavy point
at $t_0$ along a path there of length at most $|V|$. Then compare
that heavy point to the mean on $D_0$. Its squared deviation is
at most $S(D_0)$, so
\[
         S(C)\le(1+2|V|)S(D_0)+2|V|^2 J(C).
\]
With only light points the connected factor estimate suffices.
Together with \eqref{eq:energy}, these bounds give the asserted
inequality, with room in the exponent. Finally for any law $\nu$
on $C$, set $g=\sqrt{|C|\nu}$. The two entropy comparisons in
Lemma~\ref{lem:entropy} bound the loss on side $i$ below by
$\E_C\Var_C(g\mid Y_i)$ and the original divergence above by
$2(2+\log |C|)\Var_C g$. Since $|C|\le2^m$, the stated choice
of $\delta$ follows.
\end{proof}

\subsection{Sampling a large class using small circuits}

The uniform measure conditional on a label of $p$ can still be
sampled efficiently. Although the label may have exponentially
many possible values, it has the field structure in
\eqref{eq:shape}. The following implementation avoids computing
the size of a product of many classes.

\begin{lemma}\label{lem:rectangle}
For a circuit at length $u$ with size bound $s=(u+2)^k$, an
address at any accessible level $n\le s$ can be supplied with a
sample from its class $C$ within total variation $1/(100s)$ of
uniform, using polynomially many fair bits. The sampler uses one
parallel oracle layer for the label of $p$ and ordinary gates in
the permitted depth. The random bits can be supplied consistently
on all repeat queries within a trial of
Lemma~\ref{lem:compile}.
\end{lemma}

\begin{proof}
Read the label fields in parallel. All individual classes, their
sizes and lists of members are available by small tables indexed
by those fields. Whether $W$ contains $w$ or $t_0$ is a conjunction
of coordinate tests. The case $W'=\varnothing$ is exactly $W=\{w\}$,
also testable coordinatewise.

If the heavy rectangle is empty, sample directly from $L'$ at
$t_0$. Otherwise choose a uniform point of $V'$ and, independently,
a uniform letter in each of the word factors of $W$. Accept if
the resulting pair lies in $Z$. Conditional on acceptance it is
uniform on $C$. The acceptance probability is at least
$1/(2|V|)$, since at least one heavy point is available and at most
half the word choices are removed when $W'$ is nonempty. Run
$100(s+2)^2$ attempts in parallel and take the first success by
prefix tests. At large $s$ the chance of no success is at most
$\exp(-50(s+2))$. A default value in that case contributes at
most this error.

For exact circuit resources use a grid of size the next power of
two above $10^6(s+2)^8$ for every small draw. Selecting from a
list of length $v$ by rounding its cumulative probabilities costs
at most $v$ divided by the grid size in total variation. There
are at most $100(s+2)^3$ draws with $v\le s+2$ in the parallel
attempts. A union bound, including the failure probability,
gives the claimed error, enlarging small exceptional budgets
if necessary. Each grid has polynomial size, so all conversions
are finite lookups. The acceptance tests and first-success
selection use parallel comparisons, conjunctions and disjunctions.
They have constant depth or logarithmic binary depth as required.

In the compilation proof supply one independent string of these
bits per hash bin. Use a number of bins that is a power of two
at least $1000(s+2)^3$ and at most twice that quantity.
The same transcript coupling bounds collision probability by
$\binom{s}{2}$ divided by the number of bins. Before collisions
the cumulative sampling error on at most $s$ fresh addresses is
at most $1/100$. The sum is less than $1/15$. Pinned symbols have
polynomial bit length and override sampling. After sampling we
can compute any desired observation bit of the letter using the
small field tables. Both repeat queries to different bits of a
single label and queries made adaptively to other addresses are
therefore covered.
\end{proof}

Fix a list of $j$ observers with a prescribed principal meet result
at all sufficiently late active levels. Conditional on the base,
initial data and the proposed result labels at the accessible
addresses, unexposed letters are independent and uniform within
their classes. Here, as in Section~\ref{sec:marks}, we first fix
the mask prefixes. For fixed circuit budget $k$ on inputs of
length $u$, the descriptions of the circuits and accessible
experiments have a polynomial length bound $q(u)$. We need only
the equivalence tables on $A_0,V$ for the given observers and the
proposed result, the two words, field sizes, heavy sets and mask
bits through $s=(u+2)^k$. The cardinality of the underlying lattice
never enters this count. The required principal-case conditions
are checked on those tables by full and heavy connectivity and
by the factor relations.

Apply \eqref{eq:agree} with
$T=j^2(s+2)^{21}(q(u)+2u+4)$. By Lemma~\ref{lem:var} and the
product argument in Lemma~\ref{lem:entropy} the error, after
averaging and taking the union over at most $2^{q(u)}$
descriptions, is at most $2^{-2u-4}$. Intersect over the countable
choices of budgets, observer counts and initial cutoffs. For any
common language, its actual reductions then yield a sufficiently
probable table at every late length. The pinning argument, the
sampler of Lemma~\ref{lem:rectangle}, and the majority step of
Lemma~\ref{lem:compile} compute it through the prescribed result.
Tags for the common base can be forwarded in the same query layer.
Every observer directly computes the result labels by recoding.
This proves the ambient meet assertion for principal results.

\subsection{Failure of a meet and reflection of order}

Consider an experiment witnessing a nonprincipal $p$ as in
Lemma~\ref{lem:experiment}(ii). Choose $v_1,v_2\in H$ connected
on $V$ but disconnected on $H$. Let $f$ indicate membership of
the first coordinate in the heavy component of $v_1$, with zero
on light points. Each observer computes $f$ except possibly
on light points, since its first-coordinate classes restricted
to heavy points lie in single components.

Split the $N$ addresses into consecutive blocks of at most $2^m$
addresses, with only the final block possibly shorter. The expected
number of light positions per block is at most $|L|$. For the
actual number $J$ we have $\E2^J\le e^{|L|}$ by independence.
There are at most $2^n$ blocks and $2^{\mathrm{poly}(n)}$ relevant
local descriptions for each fixed list size. Markov's inequality
with a polynomial threshold dominating the description length
plus $4n+4|L|$ gives a summable union bound. Thus almost surely
the language testing $f$ on any one chosen block at each of
any set of witnessing levels, and zero elsewhere, is common.
It uses the padded $n$-bit address as input. Block boundaries,
label tables and the exceptional answers fit polynomial advice.

Take $C$ to be the class of the $p$ label at $(v_1,t_0)$. It
contains $(v_2,t_0)$ and is connected with diameter
$D_0\le 2(ra+4)+|V|$ by the preceding argument, independent of
the failure of heavy connectivity. The result $p$ is strictly below
top since top is principal. Faithfulness implies that $F_p$ has a
nonsingleton class. Every symbol of that class occurs at least
$\lfloor r/a\rfloor$ times in $t_0$. Consequently
\begin{equation}\label{eq:lowerC}
              |C|\ge |W'|\ge 2^{\lfloor r/a\rfloor}-1 .
\end{equation}
Under the uniform law on $C$, both values of $f$ have probability
at least $1/|V|$, since each of $v_1,v_2$ occurs with every word
in $W'$ and $|C|\le |V||W'|$.

For this class a weaker loss in the entropy estimate suffices.
Put $L_g=\sum_i\E_C\Var_C(g\mid Y_i)$. Along a simple path of
length at most $D_0$ subtract the common observer mean for each
edge. Each path vertex occurs at most twice as an endpoint.
Cauchy--Schwarz gives
\[
                 (g(v)-g(v'))^2\le 4D_0 |C| L_g .
\]
Averaging over the pair gives $\Var_C g\le2D_0|C|L_g$.
Thus the entropy comparisons give an inverse loss
$\delta^{-1}\le 4D_0|C|(2+\log |C|)$, at most $2^m$ times
a fixed polynomial in $n$.

Fix the observer count, budgets for computing a common language
and a budget $l$ for proposed reductions of individual block
languages to that language. As in the proof of
Theorem~\ref{th:noise}, only the common prefix through length
$(n+2)^l$ can be used. Let $q(n)$ bound the description length of
the circuits computing that prefix from all observers and the
accessible local experiments, masks and witnesses, allowing
at most $2^{q(n)}$ such descriptions. Also allow at most $2^{q(n)}$
possible block circuits. The same polynomial description bound
applies since each accessible circuit has polynomially bounded
query lengths even from the prefix.

For one fixed description, condition on all other raw lengths,
the set of positions in $C$ at the tested level and the letters
outside $C$. The count of positions in $C$ has mean
$\lambda=N|C|/2^m$ before conditioning. Its probability of being
below $\lambda/2$ is at most $e^{-\lambda/8}$, by the same
negative exponential moment used in Theorem~\ref{th:noise}.
The remaining letters are independent uniform points of $C$.
The preceding entropy estimate and \eqref{eq:agree} imply that
except with conditional probability $2^{-q(n)-2n-4}$, agreement
of the prefixes puts the first prefix in a list of size at most
$2^{2^m Q(n)}$ for a fixed polynomial $Q$. Indeed take the
threshold exponent to be $j^2(q(n)+2n+4)$ times the upper bound on
$\delta^{-1}$, and keep the first-side outputs of at least that
conditional mass.

Each candidate prefix and one proposed circuit per block predict
the bits at all addresses. With at least $\lambda/2$ positions in
$C$, the conditional probability of any complete success is at most
\[
   2^{\,2^m Q(n)+\lceil N/2^m\rceil q(n)}
           \exp\left(-\frac{N|C|}{2\cdot 2^m |V|}\right).
\]
By \eqref{eq:lowerC}, $|C|/|V|$ grows faster than every polynomial.
Also $N/2^{2m}\ge 2^{n/2}/m$. The negative exponent therefore
dominates both positive terms and $q(n)+2n+4$, uniformly at late
levels. This bound and the small-count error are then at most
$2^{-q(n)-2n-4}$ each. After averaging and the description union
bound, the errors are summable. On intersecting over the integer
bounds, whenever witnessing levels recur infinitely often one can
defeat every countable list by choosing blocks successively at
fresh such levels, exactly as in Theorem~\ref{th:noise}. Joining
the resulting language with the lower endpoint keeps every
nonreduction and gives the relative assertion.

For order reflection use a heavy pair witnessing $x\not\le y$
in Lemma~\ref{lem:experiment}(iii). At each address hide the
distinction between the two members of the pair for every word
in $W_0$. The $y$ observer sees no distinction. Some fixed bit
of the first-coordinate $x$ label does distinguish the two.
For any fixed proposed circuit the probability of success on all
addresses for this bit is at most
\[
          \left(1-\frac{|W_0|}{2^m}\right)^N
                     \le \exp\left(-\frac{N}{2|H|}\right).
\]
Indeed conditional on the hidden positions the missing bits are
independent fair bits, and $|W_0|/2^m\ge1/(2|H|)$. The same
description union bound is summable. This proves reflection for
any pair with infinitely many witnessing levels.

\subsection{Assembling finite tables}

We summarize what has been proved on the intersection of the
probability-one events. A sequence of finite tables may be run on
successive finite blocks of active lengths. At a given stage use
every experiment for that table at least once, always choosing the
variant appropriate to the raw length. Start sufficiently late
for the size conditions. If the next stage needs a larger starting
length, repeat an experiment from the current stage on intervening
active lengths. At most finitely many initial active lengths are
omitted. Each stage needs only finitely many active lengths, since
every finite table fits eventually. This use of all sufficiently
late active lengths is essential for the top endpoint.

For each degree to be represented choose one name per stage, fixed
throughout its block. Eventual comparisons, joins, endpoints and
listed meets are then respected. Each failed comparison at infinitely
many stages gives a nonreduction. If the meet closure of a fixed
tuple is nonprincipal at infinitely many stages, its common lower
degrees have no countable cofinal family. The estimates hold for
all such choices, since at a fixed input length only the finite
data for the participating observers were counted.

\begin{proof}[Proof of Theorem~\ref{th:posets}]
Expand $Q$ by its endpoints and relations for the graphs of all
nonempty finite joins and meets and for absence of a meet in each
positive arity. These are relations, so their restrictions to a
finite induced substructure need not describe \emph{all} operations
of its internal order. For stage $i$ take a finite induced
substructure containing the endpoints and witnesses for the first
$i$ true existential sentences with quantifier-free matrix in this
countable language. List exactly the meet equations inherited
from $Q$ on these points, using sets of distinct arguments.
Any recorded operation is correct in the finite order since its
value is present. A recorded absence gives nonprincipal closure
by Lemma~\ref{lem:trace}.

Use the induction of Lemma~\ref{lem:omega} to give every point of
$Q$ a sequence of names in these tables preserving each fixed
finite diagram eventually. The initial invariant is precisely
the witness condition. For the next point, at most countably many
earlier points occur, so choose each coordinate to meet the
longest feasible initial segment of the new requirements of
length at most the stage number. Every fixed conjunction is
feasible eventually by existentially quantifying the new point.
The endpoints can be assigned their own names throughout.
Applying the block construction just proved gives all conclusions.
\end{proof}

\subsection{The existential theory with partial meet graphs}

Add to the language of Section~\ref{sec:marks} a bottom constant and
predicates $G_j(\bar x,y)$ saying that $y$ is the meet of the
$j$ displayed arguments, in every positive arity. Allow the top
constant in the bounded intervals. A meet graph is false at every
proposed value when the meet is absent.

\begin{theorem}\label{th:NP}
With this language without the top constant, the three full orders
and almost surely all the intervals of Theorem~\ref{th:B} have
the same $\mathrm{NP}$-complete existential and
$\mathrm{coNP}$-complete universal theories. The intervals have
the same respective theories among themselves also with both
constants named, with the same complexity bounds.
\end{theorem}

\begin{proof}
Name every variable and join subterm, include bottom, and include
top in a bounded test. For each tested meet guess absence or a
value, adding at most one new name per occurrence. Guess a preorder
on the names and take its quotient. Require a least bottom and,
when applicable, a distinct greatest top. Check all prescribed
joins and guessed meet values against the order of the names.
List the latter meet equations. For every guessed absence require
nonprincipal closure under just these equations. Evaluate the
matrix on the guesses, comparing a proposed graph value with the
guessed value in the quotient. This takes polynomial time, since
at most the number of names many strict enlargements can occur
in computing a closure. For actual witnesses, induction of the
order on the names and Lemma~\ref{lem:trace} verify all these tests.

Conversely a passing table can be repeated at every stage. When
top is unnamed first adjoin a fresh greatest point. This leaves
every prescribed nonempty join unchanged and augments the closure
of a nonempty set of old names by just the fresh point. It
preserves nonprincipality. The block construction realizes all
guesses. For the full orders use the interval with empty lower
mask and empty base, noting that any meet in an interval agrees
with the full meet. Indeed every full lower bound can be joined
with the lower endpoint while remaining a lower bound. Equality
alone gives hardness as in Corollary~\ref{cor:one}. Negation
yields the universal assertion.
\end{proof}

\section{One fixed copy supporting many extensions}\label{sec:fixed}

Theorem~\ref{th:posets} allows the representatives of every point
to depend on the whole poset. Here we place a countable lattice
first and keep its representatives unchanged. This will also
distinguish the effect of having countably many \emph{parameters}
from that of having countably many \emph{requirements}.

\begin{theorem}\label{th:fixed}
On the event of Theorem~\ref{th:posets}, in each indicated interval
each nontrivial at most countable bounded lattice $P$ has a fixed
bounded lattice embedding with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item This embedding extends to each bounded poset $Q$ of
cardinality at most $\aleph_1$ containing $P$ as a bounded
sublattice. The extension has all the preservation and absence
properties in Theorem~\ref{th:posets}. Up to $2^{\aleph_0}$
extensions, with repetitions allowed, can be given disjoint
images outside $P$.
\item For countable extensions with points named from a fixed
countable set, the output languages can be chosen continuously
from the codes specified below.
\item For any nonempty family in the copy of $P$, an infimum
exists in the interval exactly when some nonempty finite
subfamily has a meet below the entire family. Dually a supremum
exists exactly when a finite nonempty join dominates the family.
If either test fails, there is no countable cofinal list of common
lower bounds or, respectively, coinitial list of common upper
bounds.
\end{enumerate}
The fixed embedding and the extension representatives in
\textup{(i)} and \textup{(ii)} work in all three models at once.
\end{theorem}

Theorem~\ref{th:fixedintro} is the first part of this result,
with the extension properties as in Theorem~\ref{th:posets}.

\subsection{Combining posets over the parameter lattice}

Make the extending posets disjoint outside $P$ and keep all internal
comparisons. For points in different pieces put $x\le y$ precisely
when $x\le p\le y$ for some $p\in P$. This is the familiar order
for amalgamation over a common sublattice, as in
\cite[\S 3, Definition 2]{GS} for two lattices. A chain crossing
pieces can be shortened by replacing every intervening segment
between points of $P$ by the corresponding comparison in $P$.
It follows that the rule is transitive and creates no new internal
comparisons. Opposite comparisons through $P$ force equality
with a point of $P$, proving antisymmetry.

If $A$ is a nonempty finite subset of one piece and $y$ is an
external lower bound, choose $p_a\in P$ with $y\le p_a\le a$
for each $a\in A$. The meet of the $p_a$ in $P$ is above $y$
since the piece containing $y$ preserves that meet. Thus every
external lower bound lies below an internal lower bound. This
implies both that existing meets persist and that missing meets
cannot acquire a value. In the latter case an external greatest
lower bound would coincide with an internal one. The dual
argument applies to upper bounds and joins. In particular we
may use arbitrarily many pieces without assuming that $P$ is
locally finite.

\subsection{Finite tables independent of the extension}

Exhaust $P$ by increasing finite sets $P_i$ containing the two
endpoints. Consider all possible diagrams on $P_i$ and at most
$i$ distinct additional points occurring in some extension of
the specified kind. Additional points can belong to $P\setminus
P_i$. Record order, membership in $P$, the nonempty finite joins
and meets whose values are among the named points, and the finite
nonempty sets with no meet in the extension. Record these on
subsets, so there are only finitely many diagrams at stage $i$.
No effective enumeration is needed.

For each such diagram and each binary string of length $i$, take
a separate realizing extension with witnesses. Combine all of
them over $P$ by the preceding construction. Retain $P_i$ and
all the chosen witnesses in one finite table, with the induced
order and all meet equations true on them in the combined poset.
All recorded joins remain valid, and all recorded absences have
nonprincipal closure by Lemma~\ref{lem:trace}. Use these successive
tables in the block construction of Section~\ref{sec:partial}.
For each $p\in P$ take its own name when $p\in P_i$, and bottom
earlier. This fixes languages $X_p$ representing a bounded
sublattice before choosing any extension to be embedded.

\begin{proof}[Proof of Theorem~\ref{th:fixed}\textup{(i),(ii)}]
First consider the countable case. Use one membership bit per
potential extra point and tables of order, finite operation graphs
and missing-meet predicates on the names. Entries involving an
absent point are false. These redundant codes carry the subspace
topology of the product of their bit spaces. The assertion concerns
valid codes with these entries. Computing the extra entries from
the order alone involves countable quantification, so this
continuity assertion has a stronger input convention than an
ordinary order table.

At stage $i$ take the diagram over $P_i$ of the present points
among the first $i$ possible extra names. Select its piece by the
first $i$ bits of an interleaving of the code and an optional
infinite binary tag. Give each included extra point the corresponding
witness in the piece, using bottom when it is absent or not yet
considered. Every finite diagram on the full extension is recorded
eventually. For each fixed output bit, the stage, experiment and
all local tables were fixed in advance, and the chosen witness
uses only finitely many input bits. This proves continuity into
the product space of languages. If the codes or tags differ,
eventually the pieces are different. Their points outside $P$
are distinct. At least one direction of comparison fails at
infinitely many stages, separating their degrees by reflection.

For general $Q$, add constants for $P$ and a predicate for
membership in $P$ to the countable relational language used for
Theorem~\ref{th:posets}. At stage $i$ choose an induced table
from $Q$ containing $P_i$ and at most $i$ additional points.
Include witnesses for an initial segment of the true existential
sentences with quantifier-free matrix, requiring their constants
to lie in $P_i$. The lengths of these initial segments may be
chosen to tend to infinity, since every fixed segment needs only
finitely many constants and witnesses. The chosen diagram has
a piece in the previously fixed common table at that stage.

Assign the constants to themselves as soon as present. Enumerate
the remaining elements in order type at most $\omega_1$ and
repeat the eventual-satisfaction induction of
Lemma~\ref{lem:omega} inside the tables chosen from $Q$. Each
fixed formula uses finitely many constants, eventually all present.
Transfer each stage's choices to the corresponding witnesses of
the selected piece, using the initial segment of a tag indexing
this extension. Comparisons, existing operation equations and
absence assertions hold eventually. Elements outside $P$ are
eventually represented outside $P$ by the membership predicate.
Different tags therefore separate the copies outside $P$ as
in the countable case. This proves (i) and (ii).
\end{proof}

\subsection{Systems with fixed constants}

\begin{corollary}\label{cor:fixed}
Name the fixed copy of $P$ in Theorem~\ref{th:fixed}. Take any
system of quantifier-free formulas on at most $\aleph_1$ variables,
using order, equality, binary join, meet graphs and meet-existence
predicates of all positive finite arities. The following are
equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every finite subsystem has a solution in some bounded
join-semilattice containing $P$ as a bounded sublattice.
\item One assignment of languages solves the whole system over
the fixed copy in all three intervals simultaneously.
\end{enumerate}
For fixed finite $P$, satisfiability of an individual such formula
over this copy is $\mathrm{NP}$-complete.
\end{corollary}

\begin{proof}
Every interval itself is a bounded join-semilattice, giving necessity.
Here are details of compactness for sufficiency. Index models with
chosen assignments by finite subsystems $F$, extending each
assignment to unused variables arbitrarily. Use an ultrafilter
containing every set $\{F:F\supseteq F_0\}$ for finite $F_0$.
These sets have the finite intersection property. A maximal proper
filter containing them exists by taking unions of chains and using
Zorn's lemma. It contains one of each set and its complement,
since if a set cannot be adjoined it is disjoint from some filter
member.

In the product identify sequences equal on a filter member and
define order by comparison on a filter member. These rules give
a partial order, since finitely many conditions holding on
filter members hold on their intersection. Joins are coordinatewise.
If a tuple has a meet on a filter member, the sequence of those
values, arbitrary elsewhere, is a meet by the same finite
intersection argument. When the meet is absent on a filter
member, any proposed common lower sequence can be defeated by
choosing there, wherever it is a lower bound, a lower bound
not below it. Thus meet graphs and existence predicates have the
intended truth values. Complements and finite intersections now
verify all Boolean combinations, and each required formula holds
since it was included on a filter member. The constants form a
bounded copy of $P$.

Reduce the resulting structure to size at most $\aleph_1$ as
follows. Start with the assigned points and parameters. Repeatedly
close under binary joins, existing nonempty finite meets, and the
following choices. For each finite nonempty tuple lacking a meet
and each current common lower bound add a lower bound not below
that candidate. Iterate for countably many steps. The union has
size at most $\aleph_1$ and preserves every relevant assertion,
since each tuple and candidate appeared at a finite stage.
Theorem~\ref{th:fixed}(i) now gives (ii).

For finite $P$ include its finite diagram of distinct points,
endpoints and binary operations in the test of
Theorem~\ref{th:NP}. A successful guess realizes a bounded
join-semilattice over $P$, so the preceding implication transfers
the solution to the fixed copy. Conversely the fixed interval is
already a model for necessity. Equality gives the same hardness
as before.
\end{proof}

\subsection{Infinite joins and meets in the copy}

\begin{proof}[Proof of Theorem~\ref{th:fixed}\textup{(iii)}]
A finite meet below the family is a greatest lower bound. Suppose
there is no such meet, enumerate the family as $a_1,a_2,\ldots$,
and put $p_s=\bigwedge_{j\le s} a_j$ in $P$. For upper bounds
instead suppose the dual test fails and put
$p_s=\bigvee_{j\le s}a_j$. Fix one model. Given a countable list
of representatives $Y_i$ of common lower bounds, $X_{p_s}$ does
not reduce to any $Y_i$, since this would put $p_s$ below the
whole family. In the upper case no common upper $Y_i$ reduces to
$X_{p_s}$ by the dual argument.

At stage $s$ copy $X_{p_s}$ on a successive interval of input
lengths starting sufficiently late that all comparisons between
$p_s$ and the first $s$ terms hold in the appropriate direction
at every subsequent table. Such a start exists by construction.
Use the common bottom representative on a finite initial segment.
To determine the end of the interval, provisionally continue
with $X_{p_s}$ forever. Schedule one pair $(i,k)$ of an index and
a budget per stage, covering them all. The provisional language
differs only finitely from $X_{p_s}$. Thus in the lower case, at
an arbitrarily late input length $u$ it fails to reduce to $Y_i$
at budget $k$. In the upper case choose such a failure of reduction
of $Y_i$ to the provisional language. Start the next stage beyond
$(u+2)^k$ and late enough for its own comparisons. The selected
failure is protected in both directions.

The resulting language $Z$ retains the base branch and reduces
to the upper endpoint. For each fixed $a_j$ the relevant
comparison is implemented at all sufficiently late lengths by
the same-level recoding in Section~\ref{sec:partial}. In detail,
a query for the source bit uses the target label bits at the
\emph{same input length}, with the base branch unchanged.
All these bits therefore come from the same stage even when the
source or target is $Z$. The size and depth bounds on this recoding
are independent of $s$, which is why the successive pieces give
one reduction. Finite exceptions can be hardwired. Thus $Z$ is
a common bound in the interval defeating the entire proposed
cofinal or coinitial list.
\end{proof}

\begin{example}
Let $P$ be the countable Boolean algebra of clopen subsets of
Cantor space. The cylinders determined by the successive initial
segments of a fixed point have intersection a singleton, so their
infimum in $P$ is the empty set. Every finite meet in this
chain remains a nonempty cylinder and misses the test of
Theorem~\ref{th:fixed}(iii). In the represented interval the chain
therefore has no infimum, and its lower bounds escape every
countable list. The complements give the dual example for suprema.
\end{example}

\section{Countable systems and the first gaps}\label{sec:count}

\subsection{Solving many constraints at once}

\begin{proposition}\label{prop:compact}
The countable solvability assertion of Theorem~\ref{th:C} holds,
also with finite joins of parameters named.
\end{proposition}

\begin{proof}
First consider a countable conjunction of signed comparisons.
Any violation of Theorem~\ref{th:cuts} uses finitely many finite
paths and at most one negative comparison. In particular a failed
cut involves only finitely many parameters and the paths certifying
their membership in $U(x)$ and $L(Y)$. It would contradict finite
satisfiability. The countable criterion gives a solution.

For general formulas replace each equality by two comparisons and
name the occurring joins of parameters. Take assignments solving
successive finite initial lists, extending unused variables
arbitrarily. By diagonal extraction pass to a subsequence on which
each atomic comparison eventually stabilizes. The resulting signed
diagram is finitely satisfiable, and its signs make every original
formula true since each uses only finitely many atoms. Apply the
first paragraph. For an interval add the endpoint inequalities
for each unknown.
\end{proof}

\begin{corollary}\label{cor:interval}
In $\D_{\rm size}$ suppose that countably many requirements
\[
       l_i\le z,\qquad z\le u_j,\qquad a_h\not\le z,\qquad
       z\not\le b_t
\]
are finitely satisfiable. Either some finite subsystem has a unique
solution or an entire nontrivial interval solves the system.
\end{corollary}

\begin{proof}
A unique solution of a finite subsystem satisfies each other
requirement by finite satisfiability. Otherwise put the requirements
on each of two variables $c,d$ and add $c\le d$, $d\not\le c$.
To apply Theorem~\ref{th:cuts}, collapsing $c,d$ to $z$ verifies all
tests except those for $d\not\le c$. If there were a positive path
from $d$ to $c$, it would pass through a parameter. The finitely
many edges on that path would pin $z$ to that parameter. If a cut
for $d\not\le c$ failed, take the finite paths witnessing its upper
and lower lists. Under their collapse every solution of those
constraints is above the join of the lower list and below all upper
parameters. Failure forces equality with that join. Both situations
contradict the hypothesis on finite subsystems. The criterion hence
gives $c<d$, and every element between them works by monotonicity.
\end{proof}

As a further consequence, if a nonempty countable family in
$\D_{\rm size}$ has a supremum $a$, some finite subfamily has join
$a$. Otherwise put $z$ above the family and impose $a\not\le z$.
Every finite fragment is satisfied by a finite join. Dually, if
a countable family has an infimum $b$, then some finite subfamily
has the same infimum. If none did, one could impose all its upper
constraints on $z$ together with $z\not\le b$.

\subsection{Recovering a separating set from an arbitrary degree}

The next argument works in \emph{each} model. An order embedding
alone need not preserve a gap, since a new interpolant may lie
outside its image. We recover a separator from any proposed
interpolant by measuring local circuit budgets.

\begin{lemma}\label{lem:separator}
In any strict interval $[B,A]$ there are languages $E_S$ indexed
by $S\subseteq\N_{>0}$ such that $E_S\le E_T$ exactly when
$S\subseteq^*T$, meaning $S\setminus T$ is finite. For every
language $H$ there is a set $Z(H)$ satisfying
\[
   E_S\le H\ \Longrightarrow\ S\subseteq^* Z(H),\qquad
   H\le E_T\ \Longrightarrow\ Z(H)\subseteq^* T .
\]
\end{lemma}

\begin{proof}
For the logarithmic model only, in this proof charge an oracle gate
of arity $q$ depth $\lceil\log_2(q+2)\rceil$, retaining the bound
on the number of oracle gates per path. This changes no degree,
since a fixed budget bounds the arity polynomially and the number
of such gates by a constant. Let $b_n(A,H)$ be the least budget
for $A$ on $n$ bits through $H$ under this convention. It is finite
by hardwiring. Whenever $H\le H'$,
\begin{equation}\label{eq:budget}
                  b_n(A,H')\le C\,b_n(A,H)
\end{equation}
with $C$ depending on the fixed reduction. Indeed replacing gates
in a budget-$u$ circuit by a budget-$v$ family costs size at most
$(n+2)^{O_v(u)}$, since both number and arity of gates are at most
$(n+2)^u$. In the logarithmic model each replacement costs at most
$v$ times the old weighted charge, and nesting multiplies by at most
$v$. The constant-depth estimate is immediate.

Choose $n_i\ge16$ increasing with
\[
     b_{n_i}(A,B)>i,\qquad n_{i+1}>2^{n_i^2},
\]
possible since $A\not\le B$. Write $E_S=B\oplus A_{\{n_i:i\in S\}}$.
These degrees are in the interval, and inclusion modulo finite sets
gives reduction by masking lengths. Put
\[
               Z(H)=\{i:b_{n_i}(A,H)\le\sqrt i\}.
\]
On $i\in S$ a single tagged query has constant budget through $E_S$.
Thus \eqref{eq:budget} gives the first implication.

If $H\le E_T$ and $i\in Z(H)$, the budget through $E_T$ is at most
$C\sqrt i$. Suppose $i\notin T$. For all large $i$ the query bound
$(n_i+2)^{C\sqrt i}$ is less than $n_{i+1}$, by the growth condition.
Every accessible nonempty table on the second branch is therefore
from an earlier level with length at most $\log_2 n_i$. Replace that
branch at each gate by a hardwired table or zero. A table takes at
most $n_i$ equality tests of $O(\log n_i)$ bits, hence fixed polynomial
size and logarithmic binary or constant unbounded depth. The first
branch forwards a $B$ query, and a tag test selects the answer.
The size budget increases by a constant factor. In either depth
restriction there are at most $C\sqrt i$ replacements on a path,
each adding $O(\log(n_i+2))$ binary or constant threshold depth,
while forwarded charges do not increase. This gives
$b_{n_i}(A,B)=O(\sqrt i)$, impossible for large $i$. This proves
the second implication. Taking $H=E_T$ now gives order reflection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:C}]
We supply an explicit uncountable obstruction using a Luzin
almost disjoint family, in the terminology of \cite{RS}. Construct
infinite subsets $L_\alpha$ of $\N_{>0}$, $\alpha<\omega_1$, with
pairwise finite intersections. Take the first $\omega$ sets
pairwise disjoint. At a countably infinite ordinal $\alpha$
enumerate the earlier sets without repetitions as $C_1,C_2,\ldots$.
Take $L_\alpha$ to consist of one point
\[
             z_i\in C_i\setminus\bigcup_{j<i}C_j,\qquad z_i\ge i,
\]
for each $i\ge1$. Infinitely many choices remain at each step by
almost disjointness. Each $C_i$ meets the new set only among the
first $i$ choices. Moreover, for each fixed $m$, only finitely
many earlier sets fail to meet $L_\alpha$ above $m$.

Split the indices into two uncountable sets $I,J$. There is no
$Z$ almost containing all $L_\alpha$ for $\alpha\in I$ and almost
disjoint from all $L_\beta$ for $\beta\in J$. Otherwise, by
restricting both sides to uncountable subsets, one could put all
exceptions below a single $m$. Choose a remaining index on the
first side above infinitely many remaining indices on the second.
The last property of the construction contradicts disjointness
above $m$.

Apply Lemma~\ref{lem:separator} in any strict interval with the
requirements
\[
       E_{L_\alpha}\le z\quad(\alpha\in I),\qquad
       z\le E_{\N_{>0}\setminus L_\beta}\quad(\beta\in J).
\]
Every lower parameter is below every upper parameter. A finite
join of lower parameters, or the interval bottom in their absence,
satisfies a finite subsystem. No language anywhere interpolates,
since it would give the forbidden $Z$. This works in every model.
Proposition~\ref{prop:compact} gives the matching countable result
in $\D_{\rm size}$.
\end{proof}

If one also wants the lower and upper parameters arranged in
opposite towers, the classical Hausdorff gap theorem
\cite[Theorem 8]{Talayco} supplies two increasing towers of height
$\omega_1$ modulo finite sets, crosswise almost disjoint and with
no separating $Z$. Complement the second tower and apply
Lemma~\ref{lem:separator} exactly as above.

Corollary~\ref{cor:fixed} does not contradict this obstruction.
Its constants belong to one preselected countable bounded lattice,
whereas the separating families here may use uncountably many
parameters. It also assumes finite satisfiability over that lattice
with all named finite lattice operations preserved.

The size exponent in Theorem~\ref{th:cuts} absorbs arbitrarily many
different fixed polynomial costs across columns. Logarithmic padding
does not absorb unbounded oracle nesting, and increasing a size
exponent does not absorb unbounded threshold depth. Whether the
same countable solvability conclusion holds in the two
depth-restricted orders remains outside this argument.

\end{document}